\pdfoutput=1 %
\documentclass[11pt,a4paper]{article}
\usepackage[T1]{fontenc}
\usepackage[utf8]{inputenc}
\usepackage{lmodern}
\usepackage[a4paper,margin=2.5cm]{geometry}
\usepackage{amsmath,amssymb,amsthm}
\usepackage{graphicx}
\usepackage{booktabs}
\usepackage{array}
\usepackage{microtype}
\usepackage{xcolor}
\usepackage[hyphens]{url}
\usepackage[colorlinks=true,linkcolor=black,citecolor=black,urlcolor=blue!50!black]{hyperref}

\theoremstyle{definition}
\newtheorem{definition}{Definition}
\newcommand{\lean}[1]{\texttt{#1}}

\newcommand{\C}{\mathbb{C}}
\newcommand{\Q}{\mathbb{Q}}
\newcommand{\cl}[1]{c#1}
\newcommand{\st}[1]{s#1}
\title{The shape of a formal proof:\\ strata and clusters in the dependency graph of\\ Alp\"oge's Lean proof of the Riemann hypothesis}
\author{Nicolas Gonzalez\thanks{Independent researcher. T\"olzer Stra{\ss}e 39, 81379 Munich, Germany.
\texttt{nicolaslorenzogonzalez@gmail.com}}}
\date{November 2026; revised on 9 December 2026}

\begin{document}
\maketitle

\begin{abstract}
On 20 November 2026 Levent Alp\"oge published a proof of the Riemann hypothesis in Lean~4. The Lean Focused
Research Organization and the Mathlib Initiative have certified the statement and the proof as correct, and the kernel
check has been repeated independently. This paper does not check the proof and does not judge its mathematics. It asks
what shape the proof has. We read the compiled proof as a graph. Its vertices are 2,175,613 constants
(definitions, theorems, axioms): those of the proof and those of the libraries that it reaches. Its arrows are the 41.6 million
essential uses of one constant by another. The height of a constant is the length of the longest chain of uses below
it; the theorem stands at height 431 and rests on three axioms. Drawn by place in the source and by height, the
graph shows horizontal bands and blocks. A rule that knows no mathematics, clustering by persistence of the density,
finds twelve strata (intervals of heights) and 46 clusters (24 large, 15 smaller dense spots, 7 above height 347),
holding 92\,\% of all constants. We measure what
each stands on, and read the lower strata as steps of construction: most rise sharply just above a few constants that
very many others use, such as the complex numbers. Up to height 295 these are constants of
Lean's library. Above it the graph stands on notions the proof defines itself: a CM field with its conjugation,
Hermitian spaces over it, and their unitary groups over the adeles. The outline in Alp\"oge's note speaks of
iterated theta lifts between unitary groups. The end of the proof is small: only 72 theorems stand at height 414 or
higher. From the theorem a short chain of statements leads, through one about every Dirichlet character, down to
theta lifts between unitary groups; we describe it as a place to start. We name the clusters and say
what the picture can and cannot tell about new areas of mathematics. A further section applies four measures from
earlier work on dependencies, by Urban and co-authors, to the same graph.
\end{abstract}

\section{Introduction}\label{sec:intro}

The Riemann hypothesis says that every zero of the zeta function, other than the trivial zeros at the negative even
integers, has real part one half~\cite{riemann}. It is a statement about the prime numbers: by von Koch's theorem it is
equivalent to the bound $\pi(x)=\operatorname{li}(x)+O(\sqrt{x}\,\log x)$ for the number $\pi(x)$ of primes up to
$x$~\cite{vonkoch}, and under it Schoenfeld gave the explicit form
$|\pi(x)-\operatorname{li}(x)|<\frac{1}{8\pi}\sqrt{x}\,\log x$ for $x\ge 2657$~\cite{schoenfeld}.

On 20 November 2026 Levent Alp\"oge published a short note~\cite{note}. He writes there that he believes he has,
working with the AI model Claude, discovered a proof of the hypothesis, that the method extends to the generalized
Riemann hypothesis, and that the arguments have been formalized without assumptions. With the note came the formalization itself, as Lean
source files~\cite{sources}. The note gives no written proof. Its author says why: he is presenting a complete
argument before having mastered the mathematics around it, and he decided to present only Lean. He expects that it
``will be massively simplified''.

The Lean community mirrored the submission unchanged in a public repository~\cite{repo}. On 21 November 2026 the Lean
Focused Research Organization and the Mathlib Initiative stated jointly that both the statement and the proof of the
Riemann hypothesis are correct~\cite{blog}. Andrew Sutherland published verification files~\cite{sutherland}. He
reports, as separate checks, that by \texttt{\#print axioms} the five headline theorems depend only on the three
standard axioms of Lean; that every compiled module passes a replay by Lean's kernel; and that Lean's kernel and the
kernels nanoda and con-leche accept the full exported proof. One run of Lean's default kernel on that export took
48 hours on one thread and 82.6\,GiB of memory; with one setting of the memory allocator changed, it took 9 hours.

So there is, by these reports, a proof that a machine has checked, that is very large (the joint statement speaks of
17 million lines of code), and that nobody had written out in full for human readers when we measured it (written
accounts have been posted since; see the related work below). This raises a question that can be answered before the
mathematics is understood: what is the shape of this proof? Which parts of it rest on which, where does it leave the
known library, and where are its own notions?

\paragraph{What this paper does.} We read the compiled proof as a directed graph of constants (Section~\ref{sec:graph}),
draw every constant in one picture (Section~\ref{sec:picture}), find the dense regions of the picture by a rule that
uses positions alone (Section~\ref{sec:rule}), and measure for each region which constants it stands on
(Section~\ref{sec:strata} and Section~\ref{sec:clusters}). We then compare the proof's own setting, the tenth stratum,
with the author's own outline of the argument (Section~\ref{sec:outline}), follow the last steps of the proof from the theorem down, as a
place where a reader can start (Section~\ref{sec:steps}), say where the primes and $\pi$ stand below the theorem
(Section~\ref{sec:primes}), and discuss whether the regions mark new areas of mathematics (Section~\ref{sec:new}).
Last, we take four measures from the work of Urban and his co-authors on dependencies and apply them to this graph
(Section~\ref{sec:measures}).

\paragraph{What was found.} In short:
\begin{enumerate}\itemsep1pt
\item \textbf{The proof is one graph on three axioms.} Compiled, the proof and the libraries below it are 2,175,613 constants, joined by 41,599,271 essential uses. The theorem \texttt{riemannHypothesis} stands at height 431, rests on 1,483,147 constants, and on no axiom but Lean's three. (Section~\ref{sec:graph}; measured.)
\item \textbf{Its picture has bands, and below the thin top they are steps of construction.} Drawn by place in the source and by height, the constants lie in horizontal bands, at the same heights across the whole proof. A rule that reads only positions cuts the heights into twelve strata and, looked at more closely, into 40 peaks, each named after what it stands on. Below height 348 each band but one rises sharply just above a few constants that very many others use: the complex numbers as a field, the ring of integers of a number field, the adele ring. The two highest strata, from height 348 on, are thin and of another kind: no constant carries them. Inside the bands the rule finds 46 dense blocks: 24 large clusters, 15 smaller dense spots, and 7 clusters in the thin top of the picture. (Section~\ref{sec:strata}; the counts measured, their interpretation a reading.)
\item \textbf{The brightest band is a method, not a subject.} At height 46, 88,901 constants stand directly on one lemma of \texttt{omega}, Lean's procedure for facts about whole numbers. They are small facts about sizes and indices. This shows how the proof was written, not what it is about. (Section~\ref{sec:strata}; the counts measured, their interpretation a reading.)
\item \textbf{Above height 295 the proof stands on its own notions.} In the ten lower strata the constant on which the largest number of constants stand directly is one of Lean's library; the highest of these stands at height 295. Above it the graph stands on notions the proof defines itself: a CM field with its conjugation, Hermitian spaces over it, and their unitary groups over the adeles. One cluster, Sources, defines them; with the three large clusters that use them it holds 175,284 constants, 121,415 of them below the theorem. In the two highest strata the constant most stood on is the proof's own. (Sections~\ref{sec:strata} and~\ref{sec:outline}; the counts measured, their interpretation a reading.)
\item \textbf{The proof's own setting speaks the language of the author's outline.} The author's note lists iterated theta lifts between unitary groups, a seesaw and Siegel's mass formula. The constants of the proof's own setting, the last dense stratum, bear names that speak of Hermitian spaces, unitary groups over the adeles, theta functions and a seesaw. This is a match of names, and an expected one: the note calls its outline ``a rough timeline Claude provided after a thorough search''. It is not a reading of the argument. (Section~\ref{sec:outline}; a reading.)
\item \textbf{The end of the proof is small, and it can be read.} From height 348 on the picture is thin: the two highest strata hold 16,295 constants, 94\,\% of them theorems, and only 72 constants stand at height 414 or higher, all of them theorems. Followed down from the theorem, 12 of them and a few statements further down form a short chain: the Riemann hypothesis follows from a statement about every Dirichlet character, and that statement from a bound on an interval that the proof calls a window, from Galois representations, and from theta lifts between unitary groups. A reader can start here. (Section~\ref{sec:steps}; the counts measured, their interpretation a reading.)
\item \textbf{The bands are firm, the blocks are not.} Run with other numbers, the rule cuts the heights at the same places: the cuts near 39, 66, 126, 185, 222 and 277 appear in all nine settings tried. The three cuts above them, found by reading the heights relative to their trend, are less firm: each appears in 12 to 16 of 17 settings. The number of clusters is not firm: that of the first rank moves between 18 and 35, that of the second rank between 8 and 23, that of the thin top between 5 and 9. So the 46 clusters are regions that a rule finds, named so that they can be spoken of. They are not 46 subjects. (Appendix~\ref{app:sens}; the counts measured, their interpretation a reading.)
\item \textbf{The primes and $\pi$ lie below the theorem.} The definition of a prime, the Euler product of the zeta function and the number $\pi$ are constants of the graph, at heights 19, 307 and 170, and the theorem rests on all three. What the theorem then says about the primes, and the way from the primes back to $\pi$, is classical mathematics on paper. (Section~\ref{sec:primes}; measured.)

\end{enumerate}

\paragraph{What it does not do.} It does not check the proof; that was done by others~\cite{blog,sutherland}. It does
not explain why the argument works. Where we say what a constant or a cluster ``is'', this is a reading of the wording
of Lean statements, made with an AI model and not reviewed by a mathematician who knows the proof
(Section~\ref{sec:limits}). All counts, in contrast, are measured and can be measured again. In the list above each
finding is marked as measured, as a reading, or as counts that are measured with an interpretation that is a reading.

\paragraph{Related work.} The dependencies between the items of a formal library have been extracted and measured
before: Alama, Mamane and Urban did so for Coq and Mizar~\cite{alama}, and Blanchette, Haslbeck, Matichuk and Nipkow
measured the sizes and the dependencies of Isabelle's Archive of Formal Proofs~\cite{afp}. Kaliszyk and Urban searched
the graphs of inferences of HOL Light and Flyspeck for useful lemmas; among their measures of a lemma are the number
of its recursive uses and the length of the longest chain of inferences below it, counted down to the nearest named
lemma~\cite{kaliszyk}. Our height (Definition~\ref{def:height}) is that length counted down to the bottom of the
graph. For Lean, Carneiro's
Lean4Lean is an external checker written in Lean itself~\cite{lean4lean}. Our reader of compiled modules takes in the
same constants as such a checker, and checks nothing. What we read with it is one proof, for which no complete written
proof had been made public when we read it.

\paragraph{Guides to the mathematics.} Written guides to the proof appeared within days of the note, each made with AI
models:
Naskr\k{e}cki's guide and map, made with Claude under his direction~\cite{naskrecki}, which reads the argument
backwards from the theorem and links its steps to declarations of the Lean source; a preliminary note by Zhang on the
sources and the history of the mathematics in it, which he rewrote from a summary written by an AI model~\cite{zhang};
and a working guide for the zeta function, written by AI models at the behest of Rubinstein, which reduces the Riemann
hypothesis to thirteen numbered hypotheses, none of them proved there outright~\cite{rubinstein}. A shorter Lean proof
based on Alp\"oge's was published on 25 November 2026 by Sernau, with colleagues at Anthropic and
Claude~\cite{grhlean}; we read the original submission only. Many more texts have appeared since. A review of the
preprints of the first six days counts 89 documents, 20 of them expositions or reconstructions, none of them peer
reviewed~\cite{takreview}. Among the later ones are an expository account by Banks~\cite{banks} and a written proof
by Liu, which follows Sernau's shorter arrangement and not the submission we read~\cite{liu}. We have not read these
accounts as mathematics and do not judge them. All of these texts follow the mathematics.

\paragraph{Other readings of the dependencies of this proof.} Others have read, as we do, what depends on what in this
proof. We learned of their work on 9 December 2026, after our measurements were made; several of these texts are
earlier than ours. We name those we found, by what they read.

\emph{The chain below the theorem.} Jaswal states the five final theorems in ordinary notation and follows the chain
of declarations behind them~\cite{jaswal}. Zhuk gives an index of 240 declarations, each with the final theorems that
reach it~\cite{zhuk}. Gifford traces the route from \lean{riemannHypothesis} down to the inequality that Rubinstein's
guide calls~(M)~\cite{gifford}. Section~\ref{sec:steps} reads the same end of the proof from the graph.

\emph{The source as a whole.} Park parses all 175,187 source files, counts 1,061,425 declarations, separates the part
that he finds to be new (24\,\% of the lines) from mathematics proved again from the literature, and observes that
the imports between modules concentrate on a few modules~\cite{park}.

\emph{The compiled proof.} A repository published under the account name sounkou-bioinfo builds, from the export that
the independent kernels checked, a graph of 1,468,418 declarations with 116,225,516 direct uses, and counts what lies
below named declarations~\cite{sounkou}. Schiller builds the submission from its source and finds 1,478,219 constants
below \lean{riemannHypothesis}, by two traversals that agree~\cite{schiller}. Both were written to examine an
objection by J.~L.~Nielsen, which we know only through these two texts: that the formalization fails because
geometric witnesses in it are trivial or degenerate. Both find, on the route of the theorem, a predicate that is
constantly true. Schiller reports that the statement proved is Mathlib's, that the objection does not establish that
the theorem is invalid, and that his audit is not a certification of the proof; the repository concludes that the
derivation that was checked does not take its conclusion from these witnesses. Kadlec audits what lies below the
theorem for the principal character~\cite{kadlec}. Takamatsu and fourteen co-authors build, from the compiled files of
a branch that volunteers consolidated, an index of which declaration uses which~\cite{takamatsua}, and trace
declarations across three versions of the proof~\cite{takamatsub}; they report the longest chain of uses between
modules, 147 steps in the consolidated branch and 47 in the condensed version, and draw the modules of the condensed
version by that depth. A page with a treemap of the submission gives 203 for its longest chain of imports between
modules~\cite{treemap}. Hassanat extracts the graph below the theorem of the condensed version, to divide its 802
files among reviewers~\cite{hassanat}.

\emph{Clusters.} Askianakis takes a published graph of the declarations of the source (1,063,440 declarations, of
which 807,003 lie below the five final theorems), groups theorems and lemmas by what they use and by what uses them,
and separately by communities of links, and uses the groups to guide what he reads; he examines 58 steps of the proof
and compares each with earlier mathematics~\cite{askianakis}.

\paragraph{What this paper adds.} It measures the whole compiled graph together with the libraries below it, down to
the axioms: the height of each of its 2,175,613 constants, the strata and clusters that a rule finds in a picture of
all of them, what each region stands on, and where the last steps of the proof stand in that picture. As far as we
can tell from their texts, none of the works above gives the height of a constant; the chains they report are chains
between modules. The clusters of~\cite{askianakis} are groups of declarations with like uses, or with many links
between them; ours are dense regions of a picture drawn by place in the source and by height, found without the
links. The counts of these works and ours are compared in Section~\ref{sec:limits}. Section~\ref{sec:measures} goes the
other way: it applies measures of earlier work, those of~\cite{alama,kaliszyk} among them, to this graph.

\paragraph{A companion site.} The findings can be looked at, constant by constant, on a site that goes with this
paper. Its pages follow the sections of the paper, and its texts for the findings and for the last steps of the proof
are the ones printed here. The site is not public at the time of writing, for the reason given in
Section~\ref{sec:limits}, and the paper does not depend on it.

\paragraph{This version.} The measurements, the figures, the tables and the text are those of 26 November 2026, with
the exceptions named here. On
9 December 2026 the paragraphs on related work above, one sentence at the start of Section~\ref{sec:steps}, the entry
on counts by others in Section~\ref{sec:limits} and the references were revised, to take in work that had appeared by
then and one earlier paper that we had missed~\cite{kaliszyk}. The addresses cited were looked at again on that day;
where a page had changed, its reference says so. Section~\ref{sec:measures} was added on the same day: its numbers
were measured then, on the store of 23 November 2026 that the rest of the paper was measured on.

\section{The proof as its author describes it}\label{sec:author}

\paragraph{The statement.} The final theorem is the constant \lean{riemannHypothesis}. Its statement is the
proposition \lean{RiemannHypothesis} of Lean's mathematical library Mathlib~\cite{mathlib}: for every complex number
$s$ with $\zeta(s)=0$ that is not a negative even integer and not $1$, the real part of $s$ is $\tfrac12$. The
submission has five final theorems; the community's repository describes them as the Riemann hypothesis and the
generalized Riemann hypothesis for Dirichlet $L$-functions~\cite{repo}. In the graph of Section~\ref{sec:graph}, the
proof of \lean{riemannHypothesis} has a single essential use: the constant \lean{rhOfAll}, one step below it; its
statement has one, \lean{RiemannHypothesis}.

\paragraph{The idea, in the author's words.} The note~\cite{note} places the argument in the line of Stepanov's method
for the Riemann hypothesis for curves over finite fields, introduced for hyperelliptic curves over prime
fields~\cite{stepanov} and extended to all curves by Bombieri~\cite{bombieri}; in it an auxiliary function is made to
vanish to high multiplicity. The author writes that ``multiplicity is hard to find over the integers'' and that the argument
obtains it by ``chaining theta lifts'' in an automorphic setting; for the von Mangoldt sum of length $X$ the chain has
length about $\sqrt{X}$.

\paragraph{The outline.} The last section of the note is a list of twenty dated steps. The author calls it a rough
timeline, says that Claude provided it, and warns that he may have to edit some of the descriptions. We quote a few
of its entries, since they name the mathematics that Section~\ref{sec:outline} will look for in the graph:
\begin{itemize}\itemsep1pt
\item a Stepanov determinant, and a positivity statement $W(\mathbf{1}_S)\ge 0$ obtained through a determinant;
\item determinants ``containing the desired periods, indeed GGP periods'' (compare~\cite{ggp});
\item ``iterated theta lifts $U(X_0)\to U(X_1)\to\cdots\to U(X_m)$ between totally definite unitary groups'', which
      win multiplicity $m$, with $m$ of the size of $\sqrt{X}$;
\item norms of the lifts, with divisibility proved ``via Chowla--Selberg, Weyl, and Siegel mass''
      (compare~\cite{siegel});
\item a seesaw: ``the period of the iterated lift is a Bessel period independent of the Hecke characters''
      (compare~\cite{kudla});
\item an Iwasawa tower, Bost's slope inequality, a relative trace formula, and a weakening of Vandiver's conjecture;
\item ``computation of covolumes, theta series' index, congruences between lifts and forms''.
\end{itemize}
The last entry reads ``GRH''. We take this list as what it is: the author's own first account, not a proof. Theta
lifts between unitary groups are defined by means of the Weil representation~\cite{weil}, and the correspondence they
belong to goes back to Howe~\cite{howe}; the reader will meet several of these names again as names of constants.

\section{From a compiled proof to a graph}\label{sec:graph}

\subsection{Constants and uses}

A Lean development is compiled into modules. A compiled module holds \emph{constants}: every definition, every theorem
and every axiom is one, and so are the constants that Lean generates for a declaration (the constructors and the
recursor of a structure, equation lemmas, auxiliary proofs)~\cite{lean4}. A constant has a type, which is its statement,
and usually a value, which is its body or its proof. A constant $T$ \emph{uses} a constant $O$ when $O$ occurs in the
type or in the value of $T$.

We read three bodies of compiled modules. The first is the submission: 175,187 modules, as the community compiled
them from the unchanged submission with Lean~4.33.1 and made them public in the cache of compiled modules of its
repository~\cite{repo} (revision \texttt{e50d0981} of the branch \texttt{alpoge}; the cache is described in the file
\texttt{verification/CACHE.md} of that branch); each archive was checked against the SHA-256 that the index of the
cache gives for it. The second is Lean's core, from the release of
Lean~4.33.1, with which we count the packages Batteries, Aesop and Qq. The third is Mathlib at commit
\texttt{0df444a3}, which the submission pins, from Mathlib's own cache. Each module was read on its own by a small
Lean program that walks a compiled module as data (\lean{Lean.readModuleData}): it builds no environment and runs no
code of the module. For each constant it lists the kind and the constants used by its type and by its value. From the
libraries we keep only the constants that the proof reaches. Table~\ref{tab:store} gives the counts. Throughout, ``the
proof'' means the whole submission; where we mean only what the theorem uses, we say ``below the theorem''.

\begin{table}[ht]\centering\small
\begin{tabular}{lr}
\toprule
constants & 2,175,613\\
\quad theorems / definitions / axioms & 1,768,435 / 407,175 / 3\\
\quad of the proof & 1,945,519\\
\quad\quad declared in the source / generated by Lean & 1,060,641 / 884,878\\
\quad of the libraries (Mathlib 211,364, Lean's core 18,730) & 230,094\\
uses (a constant uses a constant) & 158,417,852\\
essential uses (Definition~\ref{def:essential}) & 41,599,271\\
height of \lean{riemannHypothesis} & 431\\
constants below \lean{riemannHypothesis} & 1,483,147\\
\quad of the proof (65\,\% of it) / of the libraries & 1,270,141 / 213,006\\
\bottomrule
\end{tabular}
\caption{The graph. ``Below'' a constant are all constants reached from it by a chain of uses. ``Definitions'' are all
constants that are neither theorems nor axioms, inductive types, constructors and recursors included. Lean's core is
counted with the small packages beside it (Init, Lean, Std, Batteries, Aesop, Qq).}\label{tab:store}
\end{table}

The graph has no cycle. Its only axioms are the three of Lean, \lean{propext}, \lean{Quot.sound} and
\lean{Classical.choice}; the proof declares none of its own, and no constant of the proof reaches any other axiom of the
libraries. This agrees with the axiom audit reported in~\cite{sutherland}. It is a reading of the compiled modules and
not a check by a kernel.

\subsection{Essential uses and height}

A constant uses more than seventy others on average, and most of these uses are implied by others: they are the
vocabulary that every statement brings along, such as equality, the natural numbers and instances of type classes. We
leave out the uses that are implied in two steps, with one restriction for statements. A use $T\to O$ is \emph{in the
statement} of $T$ when $O$ occurs in the type of $T$, and \emph{in the value} otherwise; a constant that occurs in
both is one use, in the statement.

\begin{definition}\label{def:essential}
A use $T\to O$ is \emph{essential} unless there is a constant $U$ such that $T$ uses $U$ and $U$ uses $O$; for a use
in the statement of $T$, $U$ must also be a use in the statement of $T$.
\end{definition}

If $T\to O$ is left out, $O$ is still reached from $T$ through $U$, and no longest chain uses $T\to O$, since
$T\to U\to O$ is longer. As the graph has no cycle, it follows by induction on the difference of the heights of $T$
and $O$ (Definition~\ref{def:height}) that the essential uses reach from each constant exactly what all uses reach;
and the longest chain below each constant keeps its length. This is one step of the
transitive reduction of a directed acyclic graph~\cite{aho}: an essential use may still be implied by a longer chain,
and a use in the statement may be implied in two steps through the value. The restriction keeps, as the essential
uses of a statement, the notions it is stated with: \lean{riemannHypothesis} keeps its use of
\lean{RiemannHypothesis}, although \lean{rhOfAll}, which its proof uses, uses \lean{RiemannHypothesis} too. The
reduction keeps 26\,\% of the uses: of the 41,599,271 essential uses, 18,245,530 are in statements and 23,353,741 in
values.

\begin{definition}\label{def:height}
The \emph{height} of a constant is $0$ if it uses nothing, and otherwise one more than the greatest height of a
constant it uses. A constant $T$ \emph{stands directly on} a constant $O$ if $T$ uses $O$ and the height of $O$ is one
less than the height of $T$.
\end{definition}

The height is the length of the longest chain of uses below a constant. A constant stands directly on the constants
that give it its height. We say that $T$ \emph{rests on} $O$ when $O$ is below $T$, that is, reached from $T$ by a
chain of uses; and that $O$ is \emph{used by} $n$ constants when $n$ constants use it directly, by any use, essential
or not. There are 1,366 constants of height $0$: mostly types declared from nothing, such as the natural numbers, and
a few definitions and theorems that mention no other constant. The longest chain below \lean{riemannHypothesis} has
431 steps. Its first 133 steps lie in the proof; then it runs through Mathlib and Lean's core down to the natural
numbers.

Heights are large because Lean's elaborator makes dependencies explicit. A statement about complex matrices uses the
instance that makes $\C$ a field, which uses the instance that makes it a ring, and so on down a long ladder of
algebraic structures. The height therefore measures how much structure must be in place before a constant can be
stated and, for a theorem, proved the way the source proves it, in the terms of this particular library.

\section{The picture of every constant}\label{sec:picture}

We place each constant by two numbers. The horizontal one is its place in the run of the source files: the eight
top-level directories and the two top-level files (\lean{Main}, \lean{Statements}) of the submission that hold
constants, in the order of their names, then the libraries, each
with its modules in order. The vertical one is its height. Figure~\ref{fig:picture} shows the density of the
2.2 million points. The picture shows every constant of the submission, not only those the theorem uses: 68\,\% of all
constants lie below \lean{riemannHypothesis}, and 35\,\% of the proof's constants do not. The strata, clusters and
peaks found in it are those of the whole submission.

\begin{figure}[ht]\centering
\includegraphics[width=\textwidth]{fig-picture.png}
\caption{Every constant by place and height; darker means more constants. A column of the grid holds 2,000 consecutive
constants, a row one height. Blue lines separate the twelve strata (\st{1} to \st{12}); a full line is a cut that the
profile of heights itself makes, a dashed one a cut found relative to its trend (Section~\ref{sec:rule}). A box is
drawn around the middle nine tenths of each of the 46 clusters, in place and in height: red for the 24 clusters of
the first rank (at least 20,000 constants each), amber and dashed for the 15 of the second rank (smaller dense spots
of 2,000 to 20,000 constants), green for the 7 of the thin top (found by the same rule read on the sparse heights from
348 up); Section~\ref{sec:rule} defines the three ranks. Dotted vertical lines separate
the directories and libraries named above the frame. The proof's directories fill the left; Mathlib is the strip at
the right.}\label{fig:picture}
\end{figure}

Two things are seen at once. First, there are horizontal bands, and they lie at the same heights across the whole
proof, in directories that have nothing else in common. Second, a band is not uniform along the run: it breaks into
blocks. The profile of heights (Figure~\ref{fig:profile}) shows the bands as its broad rises. The profile is highest
at height 46, where 101,493 constants stand.

\begin{figure}[ht]\centering
\includegraphics[width=\textwidth]{fig-profile.pdf}
\caption{The number of constants at each height, on a logarithmic scale. Alternate shading marks the twelve strata.
Over the top of each of the 40 peaks stands its number and its name (Table~\ref{tab:peaks}); the names are
ours.}\label{fig:profile}
\end{figure}

The two coordinates are of different kinds. The height belongs to the graph. The place in the run is a convention: it
follows the names of the directories and files of the submission. A block is thus what one stretch of the source holds
at one band of heights; its horizontal extent reflects how the source is laid out.

\section{Strata and clusters by persistence}\label{sec:rule}

We want the bands and blocks found by a rule, not by eye. The rule is clustering by persistence of a
density~\cite{tomato,persistence}, used twice.

\paragraph{The clusters.} The picture is a grid: a column holds 2,000 consecutive constants (1,088 columns), a row
one height (432 rows), and a cell holds 4.63 constants on average. The counts are smoothed with a Gaussian whose
standard deviations are 6 columns and 2 heights (cut off at three standard deviations; beyond the edges of the grid
there is nothing). We write $d$ for $1$ plus the smoothed count of a cell. The cells are then taken from the densest
down. A cell with no neighbour taken yet (among its eight) starts a new \emph{mode}. Any other cell joins the highest
mode among its neighbours, and when two modes meet in a cell, the lower one is merged into the higher unless $d$ at
its top is at least $2.5$ times $d$ at the meeting cell. A cell whose smoothed count is below $0.65$ times the mean
count of a cell (the \emph{floor}) belongs to no mode. The modes are the candidates for \emph{clusters}; which of
them we keep, in three ranks, is said once the strata are found.

\paragraph{The strata.} The same rule is applied in one dimension to the profile of heights, smoothed with a Gaussian
of standard deviation 2, with the ratio $1.5$ and no floor. The heights are cut where the mode changes. The pieces
are the \emph{strata}; no height is left out. This gives nine strata, and the ninth runs from height 277 to height
431, the top. At this smoothing the first reading cannot cut it. Below the stratum's maximum at height 310 the profile
has a hump at heights 280 to 289; raw, its top stands 2.3 times above the pass at 295, but the Gaussian spreads the
jump at 296 into that pass, and smoothed the hump stands only 1.4 times above its pass, at 292. After the maximum the
profile falls by four powers of ten, and no rise on that slope stands $1.5$ times above its pass: what the eye sees
there are shoulders, changes of the slope, not maxima that stand out. Yet the picture shows bands there.
We find them by reading the profile \emph{relative to its trend}: the logarithm of one plus the profile is smoothed
with the same Gaussian of standard deviation 2, and the same curve smoothed with a Gaussian of standard deviation 25
is taken away. What is left stays near zero where the profile only follows its trend, and rises where the profile has
a hump or a shoulder. The same rule of persistence, with the same ratio $1.5$, cuts this curve too, at the passes
between such rises. Below height 277 it returns the cuts of the first reading, each within three heights, and no
other cut. Inside the ninth stratum of the first reading, from height 277 to the top, it has cuts at heights 292, 348
and 386, and it has them, within three heights, for trends of width 20, 25 and 30 alike; these three cuts we keep.
A fourth cut, at height 422 or 428, shows in 8 of the 17 settings of Appendix~\ref{app:sens} but, of the three
widths that are used, only for width 20; it is not kept. The lowest of the three is the one the profile itself comes
nearest to showing: the first reading cuts at 292 with the ratio $1.3$, and at 293 with a Gaussian of standard
deviation 1 at the ratios $1.3$ and $1.5$ (Appendix~\ref{app:sens}). So the ninth stratum of the first reading
becomes four strata, and there are twelve.

\paragraph{Three ranks.} A mode that gathers at least 20,000 constants is a cluster of the \emph{first rank}. A mode
of the same cells that gathers at least 2,000 constants and fewer than 20,000 is a cluster of the \emph{second
rank}: a dense spot that the eye sees in the picture and that the first threshold leaves out for its size alone.
Nothing else is changed between the two. The third rank is that of the \emph{thin top}. The highest strata, \st{11}
and \st{12}, together hold fewer than 20,000 constants (heights 348 to 431, with 16,295 constants): they cannot hold a
cluster of the first rank, and their cells lie far below the floor: a cell there holds 0.18 constants on average,
against 4.63 in the whole picture. So the same rule reads these heights on their own, with the floor at $0.65$ times
their own mean and the least size at the same share of their own constants as 20,000 is of all, which is 150. A cell
that already belongs to a cluster of the first two ranks stays there.

\paragraph{The result.} The rule finds twelve strata and 46 clusters: 24 of the first rank, 15 of the second, and 7
in the thin top. We call the 22 of the second rank and of the thin top together the \emph{smaller clusters}. The clusters of the first rank hold 1,830,005 constants, 84.1\,\% of all; those of the second rank
146,793 (6.7\,\%); those of the thin top 14,523, which is 89\,\% of the thin top. Together the clusters hold
1,991,321 constants, 91.5\,\% of all. Figure~\ref{fig:clusters} shows the cluster of every cell. We number the
clusters rank by rank; inside a rank stratum by stratum from the ground up and, inside a stratum, along the run. So
the clusters of the first rank are \cl{1} to \cl{24}, those of the second rank \cl{25} to \cl{39}, and those of the
thin top \cl{40} to \cl{46}. A cluster belongs to the stratum that holds its median height. From here on a stratum is
a band as the rule cuts it, and a cluster is a block as the rule finds it.

\begin{figure}[ht]\centering
\includegraphics[width=\textwidth]{fig-clusters.png}
\caption{The cluster of every cell of the grid. Grey cells belong to no cluster. The numbers are those of
Tables~\ref{tab:clusters} and~\ref{tab:clustersmore}; a number in a small frame is a cluster of the second rank or of
the thin top.}\label{fig:clusters}
\end{figure}

\paragraph{How firm is it?} Besides the size of a column, the rule for the clusters of the first rank has five
numbers. Appendix~\ref{app:sens} runs it again with each number changed in turn. The count of clusters moves between
18 and 35, as it must: with a higher ratio or a wider Gaussian neighbouring modes merge, and with a smaller least size
more small modes are kept. The floor hardly matters. Between 15 and 24 of the 24 clusters are found again, and between
75 and 100\,\% of the clustered constants stay with the greater part of their cluster. The smaller clusters are less
firm, as small things are: with a least size between 500 and 10,000 the second rank has between 23 and 8 clusters, and
with other numbers the thin top has between 5 and 9 clusters. If the thin top is taken from height 345, 347 or 350 and not
from 348, it has six clusters and not seven: from 345 or 347 the two smallest, \cl{42} and \cl{43}, are one, and from
350 the smallest falls below the least size. The strata are
firmer: cuts within three heights of 39, 66, 126, 185, 222 and 277 appear in all nine settings tried, a cut near 160
in eight and a cut near 53 in five; a narrower Gaussian adds finer cuts. The three cuts above 277 are less firm than
these: of 17 settings of the reading relative to the trend, 16 show the cuts near 348 and 386, and 12 the cut near
292. We do not claim that 46, or 24, or twelve is a number of nature. We claim that the picture has bands at fixed
heights and blocks inside them, and that the readings below describe regions that a rule finds.

\paragraph{What is measured for a region.} For each stratum and each cluster we count its constants by kind and by
origin, and in one pass over all essential uses we count, for every constant $O$, how many constants of the region
stand directly on $O$ (Definition~\ref{def:height}). The constants with the highest counts are what the region
\emph{stands on}. For a stratum and for a peak they are taken wherever they lie; for a cluster we list those that lie
outside it. We also list the definitions of the region that are used by the largest numbers of constants (its
\emph{notions}) and count the essential uses from each cluster to each other one.

\section{The lower strata are steps of construction}\label{sec:strata}

Table~\ref{tab:strata} lists the strata, each with the constant on which the largest number of its constants stand
directly.

\begin{table}[!htb]\centering\footnotesize
\setlength{\tabcolsep}{4pt}
\begin{tabular}{@{}l>{\raggedright}p{3.3cm}rrrr>{\raggedright}p{4.3cm}rr@{}}
\toprule
 & stratum & heights & constants & proof & thm. & stands most on & at & count\tabularnewline
\midrule
s1 & Ground, logic and counting & 0--38 & 373,404 & 72 & 80 & \texttt{Nat.\allowbreak inst\allowbreak At\allowbreak Least\allowbreak Two\allowbreak HAdd\allowbreak Of\allowbreak Nat} & 17 & 9,268 \\
s2 & Whole-number facts by omega & 39--52 & 170,266 & 93 & 92 & \texttt{Lean.\allowbreak Omega.\allowbreak tidy\_\allowbreak sat} & 45 & 88,901 \\
s3 & Finite sets and finite sums & 53--65 & 73,888 & 79 & 85 & \texttt{Fin.\allowbreak fintype} & 55 & 5,247 \\
s4 & Complex numbers and matrices & 66--125 & 471,048 & 87 & 81 & \texttt{Complex.\allowbreak instSemiring} & 103 & 9,066 \\
s5 & Integers of a number field & 126--159 & 183,488 & 94 & 80 & \texttt{IsRegularLocalRing.\allowbreak inst\allowbreak Of\allowbreak Is\allowbreak Local\allowbreak Ring\allowbreak Of\allowbreak Is\allowbreak Domain\allowbreak Of\allowbreak Is\allowbreak Principal\allowbreak Ideal\allowbreak Ring} & 144 & 9,018 \\
s6 & Analysis over $\mathbb{C}$ and schemes & 160--184 & 219,988 & 95 & 79 & \texttt{inst\allowbreak Comm\allowbreak CStar\allowbreak Algebra\allowbreak Complex} & 168 & 18,112 \\
s7 & The adeles of a number field & 185--221 & 248,254 & 97 & 80 & \texttt{NumberField.\allowbreak RingOfIntegers.\allowbreak instIsDedekindDomain} & 187 & 9,752 \\
s8 & p-adic closure and integrals & 222--276 & 156,528 & 98 & 79 & \texttt{PadicAlgCl.\allowbreak valued} & 236 & 2,501 \\
s9 & Haar measure, test functions & 277--291 & 23,070 & 98 & 86 & \texttt{MeasureTheory.\allowbreak Measure.\allowbreak is\allowbreak Mul\allowbreak Left\allowbreak Invariant\_\allowbreak eq\_\allowbreak smul} & 279 & 233 \\
\addlinespace[2pt]
s10 & The proof's own setting & 292--347 & 239,384 & 99 & 79 & \texttt{Complex.\allowbreak isAlgClosed} & 295 & 3,644 \\
s11 & Theorems on the setting & 348--385 & 14,597 & 100 & 93 & \texttt{GlobalTheory.\allowbreak GalCut.\allowbreak InScope} & 353 & 63 \\
s12 & Theta lifts to final theorems & 386--431 & 1,698 & 100 & 99 & \texttt{UpperTheory.\allowbreak V.\allowbreak Grade\allowbreak Zero\allowbreak Interpolating\allowbreak Element.\allowbreak facts} & 398 & 42 \\
 
\bottomrule
\end{tabular}
\caption{The twelve strata. The lower bounds of \st{2} to \st{9} are cuts of the profile itself; those of \st{10} to
\st{12} (292, 348, 386) are cuts of the profile relative to its trend. The names are ours; those of \st{9}, \st{11}
and \st{12} were given from the names of their constants and the wording our database keeps, and that of \st{11} is
provisional.
``Proof'' is the share, in per cent, of constants that belong to the
submission and not to a library, ``thm.'' the share of theorems. The last three columns give the constant on which
the largest number of constants of the stratum stand directly, its height, and how many stand on
it.}\label{tab:strata}
\end{table}

The pattern is the same in the eight lowest strata and in the tenth. In each the profile rises sharply one height
above a few constants that a very large number of others use (the constant most stood on is used by between 6,525
and 433,067 constants). Everything that needs such a constant, and nothing higher, stands one step above it, and so
it stands together. Outside stratum 2 the constant most stood on carries between 2 and 8 per cent of its stratum in
these nine; what it accounts for is the spike at the height just above it. The ninth stratum has no such constant.
The fact it stands on most, that a left-invariant measure is a multiple of the Haar measure (height 279), is used by
404 constants; the 233 that stand directly on it are a small part of the 1,872 at height 280, where the profile steps
from 1,122 onto a plateau of about 1,800 that lasts to height 288. The two highest strata are of another kind, though
not by the share: it is 0.4 per cent in the eleventh, below that range, and 2.5 per cent in the twelfth, within it.
What sets them apart is the count: the constant most stood on is the proof's own, not
the library's, and carries only 63 and 42 constants, against at least 233 in the ten below; and they are thin, with
about 380 and 40 constants per height against at least 1,500 below. In detail:

\begin{description}\itemsep2pt
\item[\st{1}, heights 0 to 38.] Logic, counting and the laws of arithmetic. Equality is used by 1,561,248 constants, the
natural numbers by 1,356,997. Seven in ten constants here are the proof's own: a structure stands low, because
declaring it only names its fields. A handful of lemmas which say that a number is not zero (\lean{two\_ne\_zero},
\lean{pow\_ne\_zero}, \lean{mul\_ne\_zero} and others) each carry about 9,100 constants.
\item[\st{2}, heights 39 to 52.] The sharpest band of the picture. Of its 170,266 constants, 88,901 stand directly on
one lemma, \lean{Lean.Omega.tidy\_sat}, at height 45. It belongs to \lean{omega}, Lean's decision procedure for linear
facts about integers and natural numbers. These constants are small facts about sizes and indices, each settled by the
procedure. This band is a method and not a subject.
\item[\st{3}, heights 53 to 65.] Finite sets and finite sums. It stands on the fact that the numbers below $n$ are
finitely many (\lean{Fin.fintype}, used by 433,067 constants).
\item[\st{4}, heights 66 to 125.] The largest stratum, with 471,048 constants. It stands on the complex numbers, which
in Mathlib become a semiring at height 103 and a field at height 111.
\item[\st{5}, heights 126 to 159.] It stands on the ring of integers of a number field being a commutative ring
(height 144, used by 347,493 constants) and on a fact about regular local rings at the same height.
\item[\st{6}, heights 160 to 184.] It stands most on four facts of the library: the complex numbers are a commutative
$C^*$-algebra (height 168; 18,112 constants of the stratum stand directly on it) and a complete normed field with
conjugation, of the kind Mathlib calls \lean{RCLike} (162; 4,386), schemes over a base have fibre products (169;
2,385), and an algebraic closure is a field (175; 2,102).
Here the first notion of the proof appears among the constants most stood on: the totally real subfield $F$ of the
proof's ``host'' field $E$, a CM field (\lean{Formalism.HC.HostRaw.F}, height 165, used by 97,656 constants).
\item[\st{7}, heights 185 to 221.] It stands on the ring of integers being a Dedekind domain (187) and on the adele ring
of a number field (199 to 202).
\item[\st{8}, heights 222 to 276.] It stands on the algebraic closure of the $p$-adic numbers with its valuation and
its completion (233 to 237), and on the integral (249).
\item[\st{9}, heights 277 to 291.] Just below the step at height 295, a small stratum of 23,070 constants. It stands
most on a fact of the library, a left-invariant measure on a locally compact group is a multiple of the Haar measure
(height 279, 233 constants), then on a class of test functions on the adele ring that the proof defines
(\lean{adeleClass}, 278, 216 constants) and on a second fact of the library, a finite-dimensional real space has
smooth bump functions (282, 207); the analyticity of complex-differentiable functions (286) comes further down. By their names and their
stored wording, the proof's notions on this step are representations of general linear groups induced from a
subgroup; they were not read in the source.
\item[\st{10}, heights 292 to 347.] The last dense part of the picture, with 239,384 constants. It stands most on one
instance of the library at height 295: the complex numbers are algebraically closed. Its proof in Mathlib goes
through complex analysis, which is why it stands so high. Above it the
graph no longer stands on the library. The constants most stood on after it are the proof's: its Hermitian spaces
(\lean{Formalism.\allowbreak BasicNotions.\allowbreak TH.\allowbreak HSp}, height 307, on which 1,937 constants of the
stratum stand directly), the component of the datum \lean{D7} that holds them
(\lean{Formalism.\allowbreak BasicNotions.\allowbreak D7.\allowbreak sp}, 307, 1,374), the adelic points of their
unitary groups (\lean{Formalism.\allowbreak L2.\allowbreak Theta.\allowbreak GA}, 309, 1,275), and the conjugation of
the host field (\lean{Formalism.\allowbreak BasicNotions.\allowbreak Host.\allowbreak cmStar}, 306, 778), which 74,075
constants use. In this stratum 99\,\% of the constants are the proof's.
\item[\st{11}, heights 348 to 385.] Here the picture turns thin: 14,597 constants, 93\,\% of them theorems, all but
18 the proof's. It is not a step of construction like the strata below, for no constant carries it: the one most
stood on, a property the proof calls \lean{InScope} (height 353), has 63 constants standing directly on it. The most
used theorem states a proposition the proof calls \lean{ChebotarevDegreeOne} (73 constants use it). Four of the nine
most used lie in, or state a proposition of, a part the proof calls \lean{Published}; the other five are the proof's
own lemmas. Apart from two theorems at height 371, the constants of this stratum were not read in the source.
\item[\st{12}, heights 386 to 431.] The highest stratum: 1,698 constants, all but 9 of them theorems, and no height
holds a hundred. Here stand 14 of the 19 statements of the last steps of the proof (Section~\ref{sec:steps}), from
theta lifts between unitary groups at height 389 to the theorem \lean{riemannHypothesis} at height 431; the five
final theorems stand here too, at heights 430 and 431. The reduction to
the zeta function and the definition of the statement about every character stand at heights 304 to 308, in \st{10}.
The constant most stood on, a theorem the proof calls
\lean{UpperTheory.V.\allowbreak GradeZeroInterpolatingElement.\allowbreak facts} (height 398), has 42 constants standing directly on it; the small spike at 399 stands on it.
\end{description}

\paragraph{The peaks.} A stratum is a rise of the profile that stands out at a coarse scale. Drawn on a logarithmic
scale, the profile has many more rises than twelve: spikes one
height wide, humps, shoulders on a falling slope, small rises in the thin top. We find them as the eye does, as rises
above the local trend of the curve, by the reading relative to the trend that cut the last strata, at a finer scale.
The logarithm of one plus the profile is smoothed with a Gaussian of standard deviation
$0.7$, and the same smoothed with a Gaussian of standard deviation 8 is taken away; a rise of what is left counts as a
\emph{peak} when its top exceeds the pass to a higher one by at least $\log 1.15$, a factor $1.15$ in one plus the
profile, relative to its trend. In the highest stratum, from height 386, no height holds a hundred constants, and
above height 410 none holds more than sixteen, so a rise there is a rise of one or two constants, which the first
smoothing would wipe out. So from 386, the lowest height of that stratum, the logarithm of one plus the profile is
taken as it is. Between 398 and 401 this also parts two spikes that rise by 45 and 27 constants (peaks 34 and 35),
which the smoothing would join. So found, the profile has 40 peaks
(Figure~\ref{fig:profile}). Each lies in the stratum that holds its top, and nine of the twelve strata hold more
than one; the twelfth holds eight. The number depends on how closely one looks: with the ratio between $1.1$ and
$1.5$ there are between 45 and 30 peaks, with the first width between $0.5$ and $1.5$ between 50 and 33; with the
highest stratum smoothed like the rest there are 37. Below height 386 no change of a single constant at one height
alters any peak. In the stretch read as it is, one constant more or less at one of twelve heights gives 39 or 41
peaks or moves a border between two of the peaks 37 to 40: one constant more at height 423 makes 38 and 39 one peak,
and with the ratio $1.3$ they are one.

Table~\ref{tab:peaks} names the peaks. A name says what the constants of the peak stand on; the names are ours. The
sharpest peak (7) is the band of index arithmetic. The largest (19) stands on analysis
over the complex numbers; the largest peak of the tenth stratum (28) holds the proof's own notions. Some peaks are spikes whose top stands
on a single fact of the library. At height 46, 88,901 of the 101,493 constants stand directly on one lemma of
\lean{omega} (peak 7); at height 296, 3,644 of the 4,447 stand on the fact that the complex numbers are
algebraically closed (27); at height 21, 9,133 of the 19,894 stand on the lemma that an integer power of a number
that is not zero is not zero (4). From peak 29 on nearly all constants are the proof's own (all but 292 of the 62,239;
no constant of a library stands above height 356), and only a few of them were read in the source: 93, among them
the 14 statements of the last steps that stand there (Section~\ref{sec:steps}) and 32 of the 72 theorems at height
414 or higher; the others read are further statements that the companion site explains. These peaks are named by the words of their
constants' names; in peaks 37 to 40 more than half of the
constants are theorems that were read. Apart from the reduction to the zeta function and the definition of the
statement about every character, which stand in peak 28, the last steps stand in the highest stratum: the theta lifts in peak 33, the local correspondence in 35, the Galois
representations in 36, the bound on a window in 39, the assembly in 36, 39 and 40, and the five final theorems, with
seven more theorems at heights 427 to 430, in 40. Read unsmoothed, the top splits three peaks of the smoothed reading in two
each (heights 398 to 410, 411 to 420 and 421 to 427), so it has three peaks more: a spike at 399, with the dip at 398
below it, on a list of facts about a datum the proof names for an interpolating element (peak 34), with the local
correspondence beside it in 35; the global Euler characteristic formula, reached in three steps at heights 418 to 420
(37); and the join of the bound on a window from its inputs, at heights 423 to 426 (39). Between the last two, at 421
and 422, the same formula and the Greenberg--Wiles formula are stated under bundles of hypotheses (38). The borders
of these small peaks depend on differences of one constant; they fall where the statements of the last steps lie, but
they do not show them.

\begin{table}[p]\centering\footnotesize
\setlength{\tabcolsep}{3pt}\renewcommand{\arraystretch}{0.94}
\begin{tabular}{@{}r>{\raggedright}p{3.95cm}rrrl>{\raggedright}p{5.75cm}r@{}}
\toprule
 & peak & heights & top & constants & in & most of it stands on & count\tabularnewline
\midrule
1 & Logic and counting & 0--10 & 7 & 151,221 & s1 & \texttt{two\_\allowbreak ne\_\allowbreak zero} & 9,136 \\
2 & First algebra & 11--15 & 13 & 60,777 & s1 & \texttt{Nat.\allowbreak cast\_\allowbreak add\_\allowbreak one\_\allowbreak ne\_\allowbreak zero} & 9,125 \\
3 & Numerals and primes & 16--19 & 18 & 45,964 & s1 & \texttt{Nat.\allowbreak inst\allowbreak At\allowbreak Least\allowbreak Two\allowbreak HAdd\allowbreak Of\allowbreak Nat} & 9,268 \\
4 & Powers are not zero & 20--23 & 21 & 35,298 & s1 & \texttt{zpow\_\allowbreak ne\_\allowbreak zero} & 9,133 \\
5 & Laws of powers & 24--36 & 32 & 73,669 & s1 & \texttt{zpow\_\allowbreak add} & 5,442 \\
6 & The integers as a ring & 37--41 & 38 & 13,716 & s1 & \texttt{Int.\allowbreak instRing} & 2,852 \\
7 & Index arithmetic (omega) & 42--53 & 46 & 164,648 & s2 & \texttt{Lean.\allowbreak Omega.\allowbreak tidy\_\allowbreak sat} & 88,901 \\
8 & Finite sums & 54--66 & 56 & 75,416 & s3 & \texttt{Fin.\allowbreak fintype} & 5,247 \\
9 & Double sums and open sets & 67--77 & 77 & 56,847 & s4 & \texttt{Finsupp.\allowbreak degree} & 1,237 \\
10 & Matrices & 78--93 & 84 & 127,794 & s4 & \texttt{Module.\allowbreak finrank} & 2,673 \\
11 & The real numbers & 94--100 & 96 & 59,397 & s4 & \texttt{Real.\allowbreak instLE} & 1,345 \\
12 & The complex numbers & 101--109 & 105 & 128,117 & s4 & \texttt{Complex.\allowbreak instSemiring} & 9,066 \\
13 & The complex field & 110--125 & 112 & 95,742 & s4 & \texttt{Complex.\allowbreak instField} & 7,690 \\
14 & Spectra of rings & 126--134 & 131 & 30,080 & s5 & \texttt{Real.\allowbreak instStarOrderedRing} & 1,324 \\
15 & Number fields & 135--142 & 136 & 30,808 & s5 & \texttt{Module.\allowbreak Flat.\allowbreak inst\allowbreak Of\allowbreak Is\allowbreak Dedekind\allowbreak Domain\allowbreak Of\allowbreak Is\allowbreak Torsion\allowbreak Free} & 1,037 \\
16 & The ring of integers & 143--148 & 145 & 48,035 & s5 & \texttt{IsRegularLocalRing.\allowbreak inst\allowbreak Of\allowbreak Is\allowbreak Local\allowbreak Ring\allowbreak Of\allowbreak Is\allowbreak Domain\allowbreak Of\allowbreak Is\allowbreak Principal\allowbreak Ideal\allowbreak Ring} & 9,018 \\
17 & Fields of fractions & 149--161 & 150 & 80,752 & s5 & \texttt{NumberField.\allowbreak RingOfIntegers.\allowbreak instAlgebra\_\allowbreak 1} & 3,008 \\
18 & The totally real subfield & 162--166 & 166 & 32,860 & s6 & \texttt{Formalism.\allowbreak HC.\allowbreak HostRaw.\allowbreak F} & 5,819 \\
19 & Analysis over $\mathbb{C}$ & 167--186 & 169 & 185,934 & s6 & \texttt{inst\allowbreak Comm\allowbreak CStar\allowbreak Algebra\allowbreak Complex} & 18,112 \\
20 & Dedekind domains & 187--198 & 188 & 94,809 & s7 & \texttt{NumberField.\allowbreak RingOfIntegers.\allowbreak instIsDedekindDomain} & 9,752 \\
21 & The adeles & 199--222 & 206 & 149,828 & s7 & \texttt{NumberField.\allowbreak instAlgebraAdeleRing} & 3,985 \\
22 & Normed spaces & 223--232 & 228 & 28,388 & s8 & \texttt{AlgebraicGeometry.\allowbreak IsFinite.\allowbreak inst\allowbreak Of\allowbreak Is\allowbreak Closed\allowbreak Immersion} & 681 \\
23 & The p-adic closure & 233--249 & 243 & 66,769 & s8 & \texttt{PadicAlgCl.\allowbreak valued} & 2,501 \\
24 & The integral & 250--263 & 251 & 40,635 & s8 & \texttt{MeasureTheory.\allowbreak integral} & 1,646 \\
25 & Double integrals and L$^2$ & 264--277 & 268 & 20,255 & s8 & \texttt{Matrix.\allowbreak PosDef.\allowbreak det\_\allowbreak pos} & 281 \\
26 & Invariant measure & 278--293 & 281 & 24,257 & s9 & \texttt{MeasureTheory.\allowbreak Measure.\allowbreak is\allowbreak Mul\allowbreak Left\allowbreak Invariant\_\allowbreak eq\_\allowbreak smul} & 233 \\
27 & $\mathbb{C}$ is algebraically closed & 294--301 & 296 & 26,328 & s10 & \texttt{Complex.\allowbreak isAlgClosed} & 3,644 \\
28 & The proof's own notions & 302--322 & 310 & 165,030 & s10 & \texttt{Formalism.\allowbreak BasicNotions.\allowbreak TH.\allowbreak HSp} & 1,937 \\
29 & Columns and rows & 323--336 & 323 & 36,540 & s10 & \texttt{GlobalTheory.\allowbreak Mem.\allowbreak Col2.\allowbreak TC.\allowbreak rec7} & 713 \\
30 & Convolution and heights & 337--345 & 338 & 8,295 & s10 & \texttt{GlobalTheory.\allowbreak HeightCounting.\allowbreak Up.\allowbreak oTw} & 63 \\
31 & Galois and Chebotarev & 346--371 & 355 & 13,558 & s11 & \texttt{GlobalTheory.\allowbreak GalCut.\allowbreak InScope} & 63 \\
32 & Howe duality, class fields & 372--386 & 373 & 2,219 & s11 & \texttt{PositivityTheory.\allowbreak AdelicQuotientData.\allowbreak jacquetShalikaRigidity} & 16 \\
33 & Artin reciprocity & 387--397 & 396 & 807 & s12 & \texttt{GlobalTheory.\allowbreak global\allowbreak Artin\allowbreak Reciprocity\_\allowbreak holds} & 23 \\
34 & The interpolating element & 398--399 & 399 & 147 & s12 & \texttt{UpperTheory.\allowbreak V.\allowbreak Grade\allowbreak Zero\allowbreak Interpolating\allowbreak Element.\allowbreak facts} & 42 \\
35 & Local correspondence & 400--410 & 401 & 558 & s12 & \texttt{UpperTheory.\allowbreak Zero.\allowbreak LLC.\allowbreak recTExists} & 26 \\
36 & Automorphy and lifting & 411--417 & 411 & 75 & s12 & \texttt{UpperTheory.\allowbreak V.\allowbreak HV.\allowbreak Core.\allowbreak modU\_\allowbreak of\_\allowbreak printsH} & 4 \\
37 & The Euler characteristic & 418--420 & 418 & 11 & s12 & \texttt{UpperTheory.\allowbreak V.\allowbreak HV.\allowbreak Descent\allowbreak Vanishing\allowbreak Reductions.\allowbreak adjoint\_\allowbreak lifting\_\allowbreak of\_\allowbreak cohomology} & 4 \\
38 & Greenberg--Wiles formula & 421--422 & 421 & 6 & s12 & \texttt{PositivityTheory.\allowbreak Lit1.\allowbreak GEN.\allowbreak globalEulerChar\_\allowbreak full} & 2 \\
39 & The join & 423--426 & 424 & 11 & s12 & \texttt{UpperTheory.\allowbreak LiteratureTheorems.\allowbreak galois\_\allowbreak cohomology\_\allowbreak from\_\allowbreak literature} & 2 \\
40 & The summit & 427--431 & 430 & 12 & s12 & \texttt{allChi} & 4 \\
 
\bottomrule
\end{tabular}
\caption{The 40 peaks of the profile of heights. The names are ours. ``Top'' is the height at which
the largest number of constants of the peak stand, ``in'' the stratum that holds it. The last two columns give the
constant on which the largest number of constants of the peak stand directly, and how many do.}\label{tab:peaks}
\end{table}

So the vertical order of the picture is the order in which mathematics has to be built before the argument can be
stated and carried out: numbers, the complex field, number fields, analysis and schemes, adeles, $p$-adic closures and
integration, invariant measure, and then the proof's own setting. In the ten lower strata the constant on which the
largest number of constants stand directly is a constant of the library; the highest of these stands at height 295.
In the two strata above it is a constant of the proof. Among the peaks a
notion of the proof takes that place once below it (peak 18, height 165) and from peak 28 on. The five final theorems
stand at heights 430 and 431, far above the dense part, in no cluster; from height 348 on the picture is thin.

\section{The clusters, one by one}\label{sec:clusters}

Table~\ref{tab:clusters} lists the 24 clusters of the first rank, Table~\ref{tab:clustersmore} the 15 of the second
rank and the 7 of the thin top. Each has two names: one in plain English, and one in Greek or Latin,
in the manner in which areas of mathematics have usually been named. The Greek and Latin names are coined by us; the
English ones say in plain words what a region holds, often with the name of a known notion, and do not claim that
the region is that area. Both are labels for regions and make no claim (Section~\ref{sec:new}). Appendix~\ref{app:stands} gives, for each cluster, the two constants outside it
that it most stands on and its most used notion. The clusters of the first rank were read from the wording of their
most used definitions and theorems. Those of the second rank and of the thin top were described from the names of
their constants, the wording our database keeps of each, and the measured figures (Section~\ref{sec:limits} says
which of their constants were read); the names of \cl{25}, \cl{27}, \cl{28} and \cl{30} to \cl{43} are provisional.

\begin{table}[p]\centering\footnotesize
\setlength{\tabcolsep}{3.5pt}
\begin{tabular}{@{}l>{\raggedright}p{4.3cm}lrrrrr>{\raggedright\arraybackslash}p{3.9cm}@{}}
\toprule
 & cluster & in & heights & constants & proof & thm. & below & main directories (\%)\tabularnewline
\midrule
c1 & The givens (\emph{Dedomena}) & s1 & 5--32 & 150,743 & 100 & 89 & 42 & AbelianVarietyTheory 66; AutomorphicArithmetic 19 \\
c2 & Elements (\emph{Stoicheia}) & s1 & 3--34 & 217,784 & 49 & 74 & 66 & Mathlib.\allowbreak Algebra 13 \\
c3 & Calculation I (\emph{Logistica prior}) & s2 & 45--59 & 80,617 & 100 & 93 & 76 & AbelianVarietyTheory 89 \\
c4 & Calculation II (\emph{Logistica posterior}) & s2 & 45--57 & 87,775 & 100 & 91 & 77 & LocalToGlobal 18; SharpRestriction 15 \\
c5 & Borderland (\emph{Confinium}) & s3 & 45--114 & 41,110 & 39 & 85 & 83 & Mathlib.\allowbreak Algebra 35; ReciprocityTheory.\allowbreak ReductiveGroups 14 \\
c6 & Hermitian forms (\emph{Hermitica}) & s4 & 70--116 & 268,871 & 100 & 83 & 73 & AbelianVarietyTheory 52; AutomorphicArithmetic 14 \\
c7 & Unitary groups (\emph{Unitaria}) & s4 & 73--115 & 103,863 & 100 & 75 & 66 & SharpRestriction 24; GroundTheory.\allowbreak HeightsAndTheta 22 \\
c8 & Bundles (\emph{Fasciculi}) & s4 & 92--131 & 22,110 & 100 & 80 & 71 & ReciprocityTheory.\allowbreak ReductiveGroups 60; GroundTheory.\allowbreak ProfiniteCohomology 10 \\
c9 & Toolbox (\emph{Organon}) & s4 & 54--124 & 60,913 & 0 & 85 & 96 & Mathlib.\allowbreak RingTheory 26; Mathlib.\allowbreak Topology 22 \\
c10 & Places (\emph{Loci}) & s5 & 131--157 & 65,659 & 100 & 82 & 68 & AbelianVarietyTheory 99 \\
c11 & Valuations (\emph{Valuationes}) & s5 & 130--156 & 41,468 & 100 & 82 & 79 & AutomorphicArithmetic 30; AutomorphicSpectrum 26 \\
c12 & Charts (\emph{Chartae}) & s6 & 164--182 & 69,257 & 100 & 79 & 63 & AbelianVarietyTheory 97 \\
c13 & Circle division (\emph{Cyclotomica}) & s6 & 164--195 & 41,842 & 100 & 83 & 77 & AbelianVarietyTheory 67; AutomorphicArithmetic 33 \\
c14 & Measure (\emph{Metretica}) & s6 & 163--180 & 45,813 & 100 & 81 & 78 & AutomorphicSpectrum 26; HermitianCurvature 24 \\
c15 & Change of base (\emph{Metabasis}) & s6 & 145--208 & 99,514 & 100 & 75 & 61 & GroundTheory.\allowbreak HeightsAndTheta 19; SharpRestriction 17 \\
c16 & All places at once (\emph{Adelica}) & s7 & 188--214 & 72,877 & 100 & 81 & 58 & AbelianVarietyTheory 97 \\
c17 & Symmetries of numbers (\emph{Galoisiana}) & s7 & 188--247 & 67,255 & 100 & 84 & 75 & AutomorphicArithmetic 42; AbelianVarietyTheory 36 \\
c18 & Characters (\emph{Characteres}) & s7 & 188--214 & 57,702 & 100 & 73 & 61 & LocalToGlobal 34; PeriodIntegrals 17 \\
c19 & Abelian varieties (\emph{Abeliana}) & s8 & 225--251 & 31,046 & 100 & 93 & 72 & AbelianVarietyTheory 100 \\
c20 & Periods (\emph{Periodica}) & s8 & 203--260 & 28,502 & 100 & 73 & 80 & WeilBound 41; HermitianCurvature 19 \\
c21 & Theta functions (\emph{Thetica}) & s10 & 288--327 & 66,120 & 100 & 83 & 65 & AbelianVarietyTheory 100 \\
c22 & Automorphic forms (\emph{Automorphica}) & s10 & 300--329 & 52,707 & 100 & 88 & 79 & AbelianVarietyTheory 89; AutomorphicArithmetic 11 \\
c23 & Spectrum (\emph{Spectralia}) & s10 & 288--344 & 26,920 & 100 & 82 & 76 & AutomorphicArithmetic 58; AutomorphicSpectrum 41 \\
c24 & Sources (\emph{Fontes}) & s10 & 306--326 & 29,537 & 100 & 67 & 55 & LocalToGlobal 85 \\
 
\bottomrule
\end{tabular}
\caption{The 24 clusters of the first rank. ``In'' is the stratum. ``Heights'' are those of the middle nine tenths of
the constants.
``Proof'', ``thm.'' and ``below'' are the shares, in per cent, of constants of the submission, of theorems, and of
constants that lie below the theorem \lean{riemannHypothesis}. The last column names the two largest directories of
the cluster, each with its share, when it holds at least a tenth. For the directories \lean{Development} and
\lean{Formalism} only the second part of the name is given: AbelianVarietyTheory, AutomorphicArithmetic,
AutomorphicSpectrum and WeilBound are parts of \lean{Development}; LocalToGlobal, SharpRestriction, PeriodIntegrals
and HermitianCurvature are parts of \lean{Formalism}.}\label{tab:clusters}
\end{table}

\begin{table}[p]\centering\footnotesize
\setlength{\tabcolsep}{3.5pt}
\begin{tabular}{@{}l>{\raggedright}p{4.3cm}lrrrrr>{\raggedright\arraybackslash}p{3.9cm}@{}}
\toprule
 & cluster & in & heights & constants & proof & thm. & below & main directories (\%)\tabularnewline
\midrule
c25 & Segments (\emph{Segmenta}) & s3 & 55--75 & 11,815 & 100 & 84 & 77 & SharpRestriction 74; ThetaLogCoordinates 13 \\
c26 & Flags and operators (\emph{Vexilla}) & s4 & 92--115 & 9,724 & 100 & 71 & 58 & AbelianVarietyTheory 51; CompanionTheory.\allowbreak SpectralGeometry 25 \\
c27 & One prime at a time (\emph{Localia}) & s5 & 145--159 & 13,360 & 100 & 69 & 57 & LocalToGlobal 90 \\
c28 & The library's analysis (\emph{Analytica}) & s6 & 137--204 & 14,480 & 0 & 90 & 97 & Mathlib.\allowbreak Analysis 74; Mathlib.\allowbreak AlgebraicGeometry 24 \\
c29 & Doubled groups (\emph{Gemina}) & s7 & 188--212 & 14,700 & 100 & 79 & 80 & WeilBound 82 \\
c30 & Measures and number fields (\emph{Mensurae}) & s7 & 165--211 & 6,166 & 0 & 88 & 98 & Mathlib.\allowbreak MeasureTheory 58; Mathlib.\allowbreak NumberTheory 39 \\
c31 & Projective varieties (\emph{Varietates}) & s8 & 227--253 & 10,559 & 100 & 61 & 40 & AbelianVarietyTheory 93 \\
c32 & Norms (\emph{Normae}) & s8 & 233--246 & 8,113 & 100 & 68 & 63 & LocalToGlobal 36; SharpRestriction 31 \\
c33 & Volumes (\emph{Volumina}) & s8 & 250--258 & 3,607 & 100 & 40 & 32 & SharpRestriction 58; PeriodIntegrals 30 \\
c34 & Field extensions (\emph{Extensiones}) & s8 & 239--258 & 13,545 & 100 & 66 & 61 & SharpRestriction 25; GroundTheory.\allowbreak HeightsAndTheta 16 \\
c35 & Stages (\emph{Gradus}) & s10 & 304--330 & 16,907 & 100 & 52 & 37 & AbelianVarietyTheory 93 \\
c36 & Threshold (\emph{Limen}) & s10 & 281--315 & 11,557 & 100 & 77 & 83 & WeilBound 93 \\
c37 & Lattices (\emph{Reticula}) & s10 & 308--318 & 4,792 & 100 & 49 & 30 & SharpRestriction 99 \\
c38 & Cusp forms (\emph{Cuspidalia}) & s10 & 296--318 & 4,571 & 100 & 85 & 61 & GroundTheory.\allowbreak HeightsAndTheta 40; GroundTheory.\allowbreak AutomorphicForms 34 \\
c39 & Conjugate pairings (\emph{Coniugata}) & s10 & 296--313 & 2,897 & 100 & 75 & 60 & ReciprocityTheory.\allowbreak ReductiveGroups 61; PositivityTheory.\allowbreak AutomorphicForms 24 \\
\midrule
c40 & Above Theta functions (\emph{Thetica superiora}) & s11 & 349--379 & 6,880 & 100 & 94 & 49 & AbelianVarietyTheory 100 \\
c41 & Above Spectrum (\emph{Spectralia superiora}) & s11 & 350--393 & 5,263 & 100 & 94 & 78 & AutomorphicArithmetic 53; AbelianVarietyTheory 25 \\
c42 & Examples (\emph{Exempla}) & s11 & 349--363 & 293 & 100 & 90 & 23 & LocalToGlobal 79; LocalRingCardinality 21 \\
c43 & Ties (\emph{Nexus}) & s11 & 348--360 & 178 & 100 & 72 & 49 & LocalToGlobal 100 \\
c44 & Cusp modules and reciprocity (\emph{Cuspidalia superiora}) & s11 & 349--384 & 798 & 100 & 88 & 54 & GroundTheory.\allowbreak GlobalFields 48; GroundTheory.\allowbreak AutomorphicForms 39 \\
c45 & Local sums (\emph{Synagoge}) & s11 & 352--396 & 367 & 100 & 92 & 78 & GroundTheory.\allowbreak ProfiniteCohomology 80 \\
c46 & Points and class groups (\emph{Semeia}) & s12 & 392--412 & 744 & 100 & 99 & 78 & AutomorphicArithmetic 100 \\
 
\bottomrule
\end{tabular}
\caption{The 15 clusters of the second rank (\cl{25} to \cl{39}) and, below the line, the 7 clusters of the thin top
(\cl{40} to \cl{46}). The columns are those of Table~\ref{tab:clusters}. AbelianVarietyTheory,
AutomorphicArithmetic and WeilBound are parts of \lean{Development}; LocalToGlobal, SharpRestriction,
PeriodIntegrals, ThetaLogCoordinates and LocalRingCardinality are parts of \lean{Formalism}. The names are ours;
those of \cl{25}, \cl{27}, \cl{28} and \cl{30} to \cl{43} are provisional.}\label{tab:clustersmore}
\end{table}

\paragraph{Stratum 1.} \emph{The givens} (\cl{1}) is the lowest block of the proof's largest directory. It holds the
structures in which the proof's settings are given, and bookkeeping about indices and blocks; it stands on the small
lemmas about numbers that are not zero. \emph{Elements} (\cl{2}) lies over the right half of the picture: Lean's
core, the low part of Mathlib, and the lowest constants of the later directories. Its notions are the most used of the
whole graph.

\paragraph{Stratum 2.} \emph{Calculation I} (\cl{3}) and \emph{Calculation II} (\cl{4}) are the two halves of the band
of index arithmetic, in the directory \lean{Development} and in the later directories. In each, about half of the
constants stand on the one lemma of \lean{omega} (37,654 of 80,617, and 43,340 of 87,775). Beside them stand the first
structures that need a field: models for the Weil representation in \cl{3}, and in \cl{4} the conjugation of a CM
field, Galois groups and period data.

\paragraph{Stratum 3.} \emph{Borderland} (\cl{5}) is a mixed region where the proof's last directories meet the
libraries: \lean{omega}'s own lemmas, the library's polynomials and homological algebra, and the proof's data of a
moduli problem (a host field, a datum, a level). \emph{Segments} (\cl{25}), a smaller dense spot at the end of
\lean{Formalism}, holds counts on finite sets of indices, which the proof names for segments, columns and frames.

\paragraph{Stratum 4.} \emph{Hermitian forms} (\cl{6}) is the largest cluster and the widest along the run, with
268,871 constants across nearly all of \lean{Development}. It stands on the complex numbers as a ring and a field. It holds Gram matrices of Hermitian
spaces, unitary groups, sheaves for the \'etale topology, and line bundles with their classes in the Picard group.
\emph{Unitary groups} (\cl{7}) is the same step in the later directories: unitary groups given by signatures and by
their points over an algebra, and line-bundle data on a scheme. \emph{Bundles} (\cl{8}) is the smallest cluster of the first rank; it
holds the spectrum of a ring as a scheme and the pulling back of line bundles. \emph{Toolbox} (\cl{9}) is Mathlib
itself at these heights: invertible matrices, the determinant, the $p$-adic numbers, the topology of algebraic
structures. None of its constants is the proof's. \emph{Flags and operators} (\cl{26}) is a mixed spot at the very
beginning of the run, half of it in the subdirectories of CompanionTheory (SpectralGeometry, AutomorphicTheory,
RealGroups, HarishChandraModules) and half in \lean{Development}, where its most used notion lies, a structure the
proof calls \lean{FlagCpt}; inside itself it stands on endomorphisms of complex vector spaces.

\paragraph{Stratum 5.} \emph{Places} (\cl{10}) and \emph{Valuations} (\cl{11}) stand on the ring of integers. The
first holds the finite places of the proof's two fields $F$ and $E$, the complex points of a scheme, and the smooth
vectors of a representation; the second holds valuation rings lying over a prime, the norm of a prime, and residues in
complete local rings. \emph{One prime at a time} (\cl{27}) is the same step in \lean{Formalism}: the finite places of
a number field $E$ (used by 17,545 constants), residue fields, and what is integral at one prime.

\paragraph{Stratum 6.} \emph{Charts} (\cl{12}) holds the topology of the complex points of a scheme, charts in
complex $n$-space, and Schwartz functions. \emph{Circle division} (\cl{13}) holds real subfields and the places that
split over them, rings of roots of unity, and the adele ring as a topological space. \emph{Measure} (\cl{14}) has
theorems which say that the unitary group of a Hermitian matrix is closed and that a Haar measure on it is
$\sigma$-finite. \emph{Change of base} (\cl{15}) extends furthest along the run among the clusters of the later
directories; its theorems are about group schemes pulled back to another base. Its most used notion is the totally real subfield $F$.
\emph{The library's analysis} (\cl{28}) is Mathlib again, above Toolbox: the exponential, the logarithm, $\pi$, and
the spectrum of a ring as a scheme.

\paragraph{Stratum 7.} Three clusters stand on the Dedekind property and the adele ring. \emph{All places at once}
(\cl{16}) holds the adeles of $E$ over $F$, matrices over them, and the adelic unitary group of a form.
\emph{Symmetries of numbers} (\cl{17}) holds characters of Galois groups, the special linear group over the adeles,
and the statement that a local reciprocity map exists. \emph{Characters} (\cl{18}) holds the adeles of $F$ (used by
95,777 constants), Hecke characters, and the adelic unitary group as a topological group; its most used notions lie in
modules named for the masses and volumes of a genus. \emph{Doubled groups} (\cl{29}) is the same step, four fifths of
it in the directory WeilBound, where \cl{36} and part of \cl{20} also lie; its most used notion is a group the proof
names \lean{G2}, in a part it calls \lean{Dbl}. \emph{Measures and number fields} (\cl{30}) is Mathlib's measure theory and
its number fields; the adele ring itself is a constant of it.

\paragraph{Stratum 8.} \emph{Abelian varieties} (\cl{19}) lies entirely in the directory AbelianVarietyTheory of
\lean{Development} (as does \cl{21}); its theorems say, for example, that the pullback of an abelian scheme is an
abelian scheme. \emph{Periods} (\cl{20}) stands on the
integral and holds Fontaine's period rings $A_{\mathrm{inf}}$ and $A_{\mathrm{cris}}$~\cite{fontaine}, built over the
integers of the $p$-adic complex numbers. Four smaller spots lie beside them. \emph{Projective varieties} (\cl{31})
lies mostly (78\,\%) in the subdirectory \lean{Definitions} of AbelianVarietyTheory, as \cl{19} lies wholly in its
subdirectory \lean{Proofs}; both are small parts of these subdirectories, which run through many clusters. \emph{Norms} (\cl{32}) and \emph{Volumes}
(\cl{33}), one above the other in \lean{Formalism}, stand on the $p$-adic complex numbers and on the integral.
\emph{Field extensions} (\cl{34}) holds the finite extensions of the $l$-adic numbers (used by 11,142 constants).

\paragraph{Strata 9 to 12.} No cluster has its median height in the ninth stratum. The nine clusters of the tenth
stratum and the seven of the thin top are discussed in the next section.

\paragraph{Uses between clusters.} Figure~\ref{fig:uses} counts the essential uses from each cluster to each other
cluster. Every cluster uses Elements (\cl{2}) more than any other. For every other cluster above stratum 3 the
second is Toolbox (\cl{9}), with one exception: the smallest cluster, Ties (\cl{43}), uses Sources (\cl{24}) more.
Inside each rank the matrix is close to triangular, as the heights require: a cluster uses clusters below it. Leaving
aside Elements and Toolbox, which hold the libraries, and Borderland, where the libraries meet the proof, the largest
counts from the four large clusters of the tenth stratum go from Theta functions (\cl{21}) to All places at once (\cl{16})
and to Sources (\cl{24}), from Automorphic forms (\cl{22}) to Sources and to Theta functions, from Spectrum (\cl{23}) to
Symmetries of numbers (\cl{17}), and from Sources to Characters (\cl{18}). Of the smaller clusters, Stages
(\cl{35}) is used most by Automorphic forms, and Above Theta functions (\cl{40}) uses Theta functions most after
Elements and Toolbox (16,876 essential uses).

\begin{figure}[ht]\centering
\includegraphics[width=0.8\textwidth]{fig-uses.pdf}
\caption{Essential uses between the clusters, on a logarithmic scale (the bar gives the power of ten). A row is the cluster that uses, a column the cluster
that is used; the diagonal counts the uses inside a cluster. The clusters stand in the order of their numbers: a
strong blue line separates two ranks, a thin one two strata inside a rank. The dark columns are
Elements (2) and Toolbox (9), which hold the libraries, Borderland (5), where the libraries meet the proof, and, among
the smaller clusters, the two that lie in Mathlib (28 and 30).}\label{fig:uses}
\end{figure}

\section{The proof's own setting, the thin top and the author's outline}\label{sec:outline}

The tenth stratum has four clusters of the first rank (their middle nine tenths lie between heights 288 and 344),
all of them the proof's own.

\emph{Sources} (\cl{24}, heights 306 to 326, in the directory \lean{Formalism}) is where the notions are defined on
which the other three stand: the conjugation of the host field, the Hermitian spaces of the proof's datum, and the
adelic unitary groups of these spaces. The datum is a structure the proof calls \lean{D7}. As far as its statement
shows, it holds CM data for a field $E$ over its maximal real subfield $F$, a prime, and families of Hermitian spaces
over $E$ with their ranks, signatures, embeddings and marked vectors. Around these notions stand row lattices, flags
and self-dual lattices.

\emph{Theta functions} (\cl{21}, heights 288 to 327, 66,120 constants) stands on those Hermitian spaces and unitary
groups. It holds decompositions of a Hermitian space into a smaller space and hyperbolic planes, lattices, and the
operators through which two unitary groups act together on functions. This is the setting in which theta functions and
theta lifts are defined~\cite{weil}.

\emph{Automorphic forms} (\cl{22}, heights 300 to 329) holds the adelic unitary group as a locally compact group with
its discrete subgroup of rational points, and a statement that cusp forms decay rapidly. \emph{Spectrum} (\cl{23}, the
highest cluster of the first rank, heights 288 to 344) holds square-integrable functions on the adelic quotient of the
general linear group, the cuspidal support of a representation, and the families of data that the proof runs through.

Five smaller dense spots lie beside these four in the tenth stratum; they were read from names and stored wording
only. \emph{Stages} (\cl{35}), at the left edge of the picture, holds the base, the columns and the stages from which
a definition puts a datum \lean{D7} together; it stands on the notions of Sources. \emph{Lattices} (\cl{37}) holds the
Hermitian space of the datum with its flags, row lattices and self-dual lattices: the notions on which Sources stands
in turn. \emph{Threshold} (\cl{36}) lies across the step at height 295, in the directory WeilBound (mostly its
subdirectories RepresentationTheoryGL, CoreStatements and ThetaLifts), and its contents are mixed: a type the proof
calls \lean{GAf}, an additive subgroup \lean{hermA} of square matrices, structures called frames, and blow-ups from
modules named for the resolution of singularities.
\emph{Cusp forms} (\cl{38}) holds cusp forms on the general linear group over the adeles and the additive character
of the adeles, under the names of the known theory. \emph{Conjugate pairings} (\cl{39}) holds a pairing given by a
matrix over a CM field, with its conjugation, in the directory ReciprocityTheory.

\paragraph{The thin top.} Above height 347 the picture changes its kind. The two highest strata hold 16,295 constants,
94\,\% of them theorems, and no constant carries them. Read on their own, they have seven clusters, and five of the
seven lie over clusters of the tenth stratum, in the same directories. \emph{Above Theta functions} (\cl{40}, 6,880
constants) lies over Theta functions and the first part of Automorphic forms, \emph{Above Spectrum} (\cl{41}, 5,263)
over Spectrum and the later part of Automorphic forms, \emph{Examples} (\cl{42}) and \emph{Ties} (\cl{43}) over
Sources, and \emph{Cusp modules and reciprocity} (\cl{44}) over Cusp forms. Four of them we read as the thin
continuations upwards of the clusters they lie over: each sends a larger share of its essential uses of constants
outside it to the cluster or clusters below it than any other cluster of the thin top does. Above Theta functions
sends 9.8\,\% of them to Theta functions and Automorphic forms (7.4\,\% to Theta functions alone), Above Spectrum
7.8\,\% to Spectrum and Automorphic forms, Ties 20.3\,\% to
Sources, and Cusp modules and reciprocity 3.0\,\% to Cusp forms. Examples is not such a continuation: it stands on
constants of its own (an example of a host and of a datum), and of its 4,773 essential uses of constants outside it
only 106 (2.2\,\%) go to Sources, a smaller share than Above Theta functions sends there (3.6\,\%). Among the most
used theorems of the two large ones are constants whose statements are propositions named for published results, such
as \lean{ChebotarevDegreeOne} and \lean{JacquetShalikaRigidity}; the compiled modules record each as a theorem, and
what the propositions say was not read here. \emph{Examples} holds an example of a host and of a datum; \emph{Cusp
modules and reciprocity} the cusp forms as a module, a reciprocity map and an Artin map; \emph{Local sums}
(\cl{45}), at the end of the directory GroundTheory, maps from cohomology groups of a number field to sums of local
ones. \emph{Points and class groups} (\cl{46}) is the only cluster of the twelfth stratum, at heights 392 to 412: 744
constants, all but 5 of them theorems. It stands on the theorem which states that a local correspondence exists
(Section~\ref{sec:steps}); its theorems speak of homomorphisms from the Galois group of $\Q$ into matrices that are
points of a datum, and its few notions are homomorphisms from a Galois group to class groups. The final theorems
stand above it, in no cluster.

Now compare this with the outline of Section~\ref{sec:author}. The outline speaks of iterated theta lifts
$U(X_0)\to\cdots\to U(X_m)$ between totally definite unitary groups, of a seesaw, of Siegel's mass formula, and of
periods. The constants of the proof's own setting, the tenth stratum, as we read them, are Hermitian spaces over a CM field indexed up to a
number $m$, their unitary groups over the adeles, the operators of a theta correspondence, and constants named
\lean{SeeSaw}; lower down there are constants whose names speak of the masses and volumes of a genus (in \cl{18}),
of period integrals and a mass formula for unitary groups (the directory PeriodIntegrals with its part
UnitaryGroupMassFormula, in \cl{18}), of the Siegel--Weil formula (in \cl{20}), and of models of the Weil
representation, from the lowest stratum upward (in \cl{1}, \cl{3}, \cl{10}, \cl{12} and \cl{16}). Fontaine's period
rings of \cl{20} are periods in another sense than those of the outline and are no part of this match.

This is a match of names, and an expected one: the note calls its outline ``a rough timeline Claude provided after a
thorough search'', and says that the proof was formalized with Claude, so the outline and the names of the constants
come from the same collaboration. It shows that the
vocabulary of the outline is the vocabulary on which the upper part of the formal proof stands, and it shows where in
the source that vocabulary is defined. It corroborates nothing. It is not a reading of the argument: we have not
followed how the lifts are iterated, nor how multiplicity is won.

\section{The last steps of the proof}\label{sec:steps}

Can a human reader start from this map? At one place the answer is yes: at the end of the proof. Naskr\k{e}cki's
guide~\cite{naskrecki} and Jaswal's~\cite{jaswal} also go down from the theorem, through the mathematics; here the
steps are read from the graph, with the height of each and the essential uses between them.

From height 348 on the picture is thin. Of the 2,175,613 constants, 16,295 stand at height 348 or higher, 1,493 at
height 389 or higher, and 72 at height 414 or higher. These 72 are all theorems declared in the source; 58 of them
lie below \lean{riemannHypothesis}, and 7 lie below none of the five final theorems. The end of the proof is
therefore small enough to be read statement by statement. We read 32 of the 72 and follow the chain that leads down
from the theorem: Figure~\ref{fig:steps} shows it as eight steps, which hold 12 of the 72 and seven statements
further down. A step gathers a few constants. A line between two steps is an essential use of the graph; a dashed
line means that a theorem of the upper step takes the statement of the lower step as a hypothesis.

\begin{figure}[ht]\centering
\includegraphics[width=\textwidth]{fig-steps.pdf}
\caption{The last steps of the proof, from the theorem down. A box is a step with the heights of its statements. A
line from a box down to another reads ``uses''; a dashed line reads ``takes its statement as a hypothesis''. Step 2
takes the statement of step 3 as its hypothesis; no line is drawn between two boxes of one row. A red box is a step of
the proof's own, a blue one is known mathematics, stated in the submission or in Lean's library. A dotted line runs
from a step with no step below it down to one of the two grey bars, which say what such a step stands on: from a red
box to the proof's own setting (Section~\ref{sec:outline}), from a blue one to Lean's library.}\label{fig:steps}
\end{figure}

\begin{description}\itemsep3pt
\item[1.\ The theorem] (heights 430 to 431).\\ The final theorem \texttt{riemannHypothesis} states the proposition \texttt{RiemannHypothesis} of Lean's library: every zero of the zeta function, other than the trivial zeros and the point 1, has real part 1/2. It only restates \texttt{rhOfAll}, one step below. Uses steps 2 and 3.\par {\footnotesize\raggedright Statements: \texttt{riemannHypothesis} (431); \texttt{rhOfAll} (430).\par}
\item[2.\ From every character down to the zeta function] (heights 304 to 308).\\ \texttt{Formalism.\allowbreak VW.\allowbreak rh\_\allowbreak of\_\allowbreak every} says: if the statement about every character holds, the Riemann hypothesis holds. Two known facts carry it. The L-function of the character modulo 1 is the zeta function. And if the zeta function has no zero with real part greater than 1/2 (the point 1 aside), it has no zero with real part less than 1/2 other than the trivial ones, because the functional equation pairs a non-trivial zero at $s$ with one at $1-s$. Takes the statement of step 3 as a hypothesis.\par {\footnotesize\raggedright Statements: \texttt{Formalism.\allowbreak VW.\allowbreak rh\_\allowbreak of\_\allowbreak every} (308); \texttt{Formalism.\allowbreak VW.\allowbreak rh\_\allowbreak of\_\allowbreak right} (305); \texttt{DirichletCharacter.\allowbreak LFunction\_\allowbreak modOne\_\allowbreak eq} (307); \texttt{riemannZeta\_\allowbreak one\_\allowbreak sub} (304).\par}
\item[3.\ The statement about every character] (heights 306 to 429).\\ \texttt{UpperTheory.\allowbreak EveryCharacter} is a definition of the proof. It says: for every Dirichlet character $\chi$ and every complex number $s$ with real part greater than 1/2, the value $L(\chi,s)$ is not zero; for the trivial character the point $s=1$ is left out. This is the generalized Riemann hypothesis for Dirichlet L-functions, said as ``no zero to the right of the line''. \texttt{allChi} states it as a theorem. The statements of the steps that follow all lie below it. Uses steps 4 and 6.\par {\footnotesize\raggedright Statements: \texttt{UpperTheory.\allowbreak EveryCharacter} (306); \texttt{allChi} (429); \texttt{UpperTheory.\allowbreak FinalTheorems.\allowbreak everyCharacter} (428).\par}
\item[4.\ The assembly] (heights 414 to 427).\\ The statement about every character is put together from named inputs: a bound on a window, Galois representations, a local correspondence, and statements about theta integrals (that they agree, a local matching, a bound on a covolume). The proof gathers some of them in bundles which it names after the literature. The compiled modules record the final statement without a hypothesis and with no axiom below it other than Lean's three; how each bundle is supplied was not read. Uses steps 5 and 7. Takes the statement of step 6 as a hypothesis.\par {\footnotesize\raggedright Statements: \texttt{UpperTheory.\allowbreak FinalTheorems.\allowbreak everyCharacter\_\allowbreak of\_\allowbreak row} (427); \texttt{UpperTheory.\allowbreak LiteratureTheorems.\allowbreak every\_\allowbreak character\_\allowbreak of\_\allowbreak literature\_\allowbreak of\_\allowbreak v\allowbreak Win} (426); \texttt{UpperTheory.\allowbreak Lit.\allowbreak every\_\allowbreak character\_\allowbreak of\_\allowbreak theta\_\allowbreak integrals\_\allowbreak local\_\allowbreak matching} (414); \texttt{UpperTheory.\allowbreak LiteratureTheorems.\allowbreak published\_\allowbreak results\_\allowbreak eigen} (425).\par}
\item[5.\ A bound on a window] (heights 425 to 426).\\ The statement the proof calls \texttt{VWin} says that for every character there is, for all large $X$, a window $Y\le x\le Y^2$ below $X$ on which a bound holds that the proof calls \texttt{VAt}. It is drawn from the Galois representations of the next step and from a statement on base change that the proof calls \texttt{BaseChangeIsobaricN}. Takes the statement of step 6 as a hypothesis.\par {\footnotesize\raggedright Statements: \texttt{UpperTheory.\allowbreak One.\allowbreak vwin\_\allowbreak of\_\allowbreak row} (426); \texttt{UpperTheory.\allowbreak One.\allowbreak Join.\allowbreak automorphic\_\allowbreak window\_\allowbreak of\_\allowbreak inputs} (425).\par}
\item[6.\ Galois representations for polarized pairs] (heights 414 to 415).\\ To every regular algebraic cuspidal representation of the general linear group over a CM field that forms a polarized pair with a character belongs a Galois representation of the same rank, with the properties the proof lists. The proof draws this from the theta lifts of the last step. Uses step 8.\par {\footnotesize\raggedright Statements: \texttt{UpperTheory.\allowbreak Gal.\allowbreak Int.\allowbreak galois\allowbreak Local\allowbreak Global\allowbreak Strong\_\allowbreak rec\allowbreak Parameter} (415); \texttt{UpperTheory.\allowbreak Gal.\allowbreak Int.\allowbreak galois\allowbreak Representations\_\allowbreak of\_\allowbreak theta\allowbreak Lift} (414).\par}
\item[7.\ A local correspondence] (height 400).\\ At every finite place of every number field there is a map from the irreducible representations of the general linear groups of the completion to Weil--Deligne representations, with the laws the proof lists.\par {\footnotesize\raggedright Statements: \texttt{UpperTheory.\allowbreak Zero.\allowbreak LLC.\allowbreak recTExists} (400).\par}
\item[8.\ Theta lifts between unitary groups] (height 389).\\ For a CM field, an automorphic representation of the unitary group in $n$ variables with suitable weights has a lift to the unitary group in $d$ variables, for every sufficiently large $d$. Here the theta lifts of the author's outline enter the last steps.\par {\footnotesize\raggedright Statements: \texttt{UpperTheory.\allowbreak TP.\allowbreak K.\allowbreak tLiftK} (389).\par}

\end{description}

Three things can be read off. First, what is proved at the end of the chain is not the Riemann hypothesis itself but
the statement
\lean{UpperTheory.EveryCharacter} about all Dirichlet $L$-functions. The hypothesis for $\zeta$ is the case of the
character modulo 1, by two known facts (step 2). Second, that statement is assembled from a small number of named
inputs. One of them bears a name from the author's outline: theta lifts between unitary groups (step 8). By the names
and the hypotheses of the theorems, these give Galois representations (step 6), which give a bound on a window
(step 5). Third, the steps differ greatly in height. The reduction to the zeta function stands at heights 304 to 308,
beside the library's theory of that function, while the assembly stands at height 414 and above. Between the last
steps and the dense part of the picture lie fewer than twenty thousand constants.

What this gives a reader is a place to begin and an order in which to go down. Each statement of
Figure~\ref{fig:steps} can be opened in the public source, and the graph says what it uses one step below. What
it does not give is the argument. Why the lifts can be iterated, and how that wins what the author calls multiplicity,
is in the proofs of these statements. The descriptions of the steps are readings of the wording of Lean statements
(Section~\ref{sec:limits}).

\section{Below the theorem: the primes and \texorpdfstring{$\pi$}{pi}}\label{sec:primes}

The hypothesis is a statement about the zeta function. The primes and the number $\pi$ do not appear in it. In the
graph both lie below the theorem. Table~\ref{tab:ground} lists the constants of Lean's library for the notions
involved, with their heights. The theorem \lean{riemannHypothesis} rests on every one of them.

\begin{table}[ht]\centering\small
\begin{tabular}{llr}
\toprule
notion & constant & height\\
\midrule
a prime number & \texttt{Nat.\allowbreak Prime} & 19 \\
the number of primes up to a bound & \texttt{Nat.\allowbreak primeCounting} & 52 \\
the character modulo 4 & \texttt{ZMod.\allowbreak $\chi_4$} & 71 \\
the complex exponential & \texttt{Complex.\allowbreak exp} & 141 \\
the cosine & \texttt{Real.\allowbreak cos} & 143 \\
the cosine has a zero between 1 and 2 & \texttt{Real.\allowbreak exists\_\allowbreak cos\_\allowbreak eq\_\allowbreak zero} & 169 \\
the number $\pi$: twice that zero & \texttt{Real.\allowbreak pi} & 170 \\
3.14 is less than $\pi$ & \texttt{Real.\allowbreak pi\_\allowbreak gt\_\allowbreak d2} & 188 \\
$\pi$ is less than 3.15 & \texttt{Real.\allowbreak pi\_\allowbreak lt\_\allowbreak d2} & 209 \\
the zeta function & \texttt{riemannZeta} & 301 \\
the statement of the hypothesis & \texttt{RiemannHypothesis} & 302 \\
the L-function of a Dirichlet character & \texttt{DirichletCharacter.\allowbreak LFunction} & 305 \\
the Euler product of the zeta function & \texttt{riemann\allowbreak Zeta\_\allowbreak euler\allowbreak Product\_\allowbreak has\allowbreak Prod} & 307 \\
 
\bottomrule
\end{tabular}
\caption{Primes, $\pi$ and the zeta function in the graph. Every constant of the table lies below the theorem.}\label{tab:ground}
\end{table}

Two remarks. The number $\pi$ is defined in Mathlib with no circle: it is twice the zero of the cosine between 1 and
2, and the cosine is defined from the complex exponential. So $\pi$ stands at height 170, in the stratum of analysis
over $\C$, far below the zeta function at height 301. And the Euler product, the identity that ties the zeta function
to the primes, stands at height 307, just above the statement of the hypothesis.

What the theorem then says about the primes is not in the graph. The explicit formula, von Koch's
bound~\cite{vonkoch} and Schoenfeld's constants~\cite{schoenfeld} are classical mathematics on paper, which Lean has
not checked here. Neither is the way back from the primes to $\pi$. The character $\chi_4$ modulo 4 has
$L(1,\chi_4)=\pi/4$, so its Euler product, taken in the order of the primes, gives
\[\frac{\pi}{4}=\prod_{p\ \mathrm{odd}}\frac{p}{p-\chi_4(p)}=\frac34\cdot\frac54\cdot\frac78\cdot\frac{11}{12}\cdot\frac{13}{12}\cdots .\]
The companion site follows these consequences as paths and marks every step as formal or classical.

\section{Are the clusters new areas of mathematics?}\label{sec:new}

The question that started this work was whether the clusters of the picture mark new areas of mathematics. The
picture alone does not decide it. What can be said is this.

Most clusters are not areas. A cluster is, as a rule, the work of one part of the source on one step of the
construction, and at one step a proof needs algebra, geometry and analysis together. Hermitian forms (\cl{6}) holds Gram matrices, \'etale
sheaves and Picard groups, because all three are first stated once the complex numbers are a field. Four clusters hold
the libraries (\cl{2}, of which half is the library, and \cl{9}, \cl{28} and \cl{30}, all of it), one is a border
(\cl{5}), and two are a method (\cl{3}, \cl{4}). Most clusters of the second rank are the same kind of thing at a
smaller scale: one step of the construction in a shorter stretch of the source. The two that hold the library spread
over two and three strata (\cl{30}, \cl{28}), and two lie across a cut, with a quarter of each in the stratum next to
its own: Segments (\cl{25}) across height 66, and Threshold (\cl{36}) across the cut at 292.

What is the proof's own shows in two places. Low down it is the method just named: tens of thousands of small facts
about indices, each proved by a decision procedure. This is a mark of how the proof was written. High up, in
\cl{21} to \cl{24}, it is a setting: known objects (CM fields, Hermitian forms, unitary groups over the adeles, theta
functions) arranged in the proof's own structures and under its own names, at a scale of some 175,000 constants. If
the proof opens a new area, this is where the graph says to look for it. Whether it does is a question for readers of
the mathematics. Above that setting the picture is thin: 94\,\% of its 16,295 constants are theorems, no constant
carries it, and five of the seven clusters of the thin top lie over clusters of the setting, most of them as their
thin continuations upwards (Section~\ref{sec:outline}). Described from the names of their constants and their stored
wording, these clusters look like stretches of the argument rather than new areas; apart from 56 statements in Above
Spectrum and in Points and class groups, two of them statements of the last steps (Section~\ref{sec:steps}), their
constants were not read in the source (Section~\ref{sec:limits}).

We named the clusters all the same, in plain words and in Greek or Latin, because a region that can be found again
should have a name by which it can be spoken of.

\section{Four measures from earlier work on dependencies}\label{sec:measures}

The measures of the sections above are this paper's own. This section takes four from the work of Josef Urban and his
co-authors and applies them to the same graph. It was added on 9 December 2026. The first three are measured on the
whole store (to count what rests on what, a program carries for every constant the set of the constants below it);
the fourth reads the text of two other developments.

\subsection{What rests on what, item by item and file by file}

Alama, Mamane and Urban~\cite{alama} extracted the dependencies of two libraries written by people, the Coq
repository at Nijmegen (CoRN) and one hundred articles of the Mizar library (MML). For each they give the number of
pairs of items of which one depends on the other, directly or not; the probability $P$ that of two items one depends
on the other; and the number of items that must be checked again when one item changes. They measure item by item,
and file by file: an item then depends on every item of every file that its file depends on.
Table~\ref{tab:deps} sets the proof beside their numbers. Its items are the 1,945,519 constants of the proof; file by
file, a constant depends on every constant of every module that its module imports, directly or not.

\begin{table}[ht]\centering\small
\setlength{\tabcolsep}{4pt}
\begin{tabular}{lrrrrrr}
\toprule
 & \multicolumn{2}{c}{CoRN~\cite{alama}} & \multicolumn{2}{c}{MML~\cite{alama}} & \multicolumn{2}{c}{this proof}\\
 & by item & by file & by item & by file & by item & by file\\
\midrule
items & 9,462 & 9,462 & 9,553 & 9,553 & 1,945,519 & 1,945,519 \\
pairs that depend & 3,614,445 & 24,385,358 & 7,258,546 & 34,974,804 & 708,771,372 & 103,859,433,780 \\
$P$ (\%) & 8.1 & 54.5 & 15.9 & 76.7 & 0.037 & 5.5 \\
to check again, mean & 382 & 2,577.2 & 759.8 & 3,661.1 & 364.3 & 53,383.9 \\
to check again, median & 12.5 & 1,183 & 155.5 & 2,377.5 & 56 & 1,933 \\
 
\bottomrule
\end{tabular}
\caption{The measures of Alama, Mamane and Urban. The four columns on the left are those of their Table~1; $P$ is
computed here from their pairs and items. On the right the constants of the proof, by their essential uses (which
reach what all uses reach) and by the imports of their modules.}\label{tab:deps}
\end{table}

Item by item, 364 constants rest on a constant of the proof on average. That is about as many as rest on an item of
CoRN, although the proof has two hundred times as many items; so $P$ is small. File by file the average is 53,384. The
two ways of counting differ by a factor of 147 in the number of pairs, where the factor is 6.7 for CoRN and 4.8 for
the Mizar articles. In this proof the imports of a module say little about what a constant needs: the fine
dependencies that~\cite{alama} argue for matter here far more than in the two libraries. The longest chain of imports
between the proof's modules has 202 steps (the treemap of~\cite{treemap} gives 203, which would be the same chain
counted by its modules).

With the libraries below it the graph has 44,093,977,395 such pairs among its 2,175,613 constants: $P$ is 1.9\,\%, and
on average 20,267 constants rest on a constant, the median being 65. The program that counted the pairs was written
apart from the one behind Table~\ref{tab:store}. It finds the same height for every constant and the same 1,483,147
constants below \lean{riemannHypothesis}. Of these, 52,537 lie below its statement, Mathlib's definition
\lean{RiemannHypothesis}: what the theorem says rests on 3.5\,\% of what its proof rests on.

\subsection{Which constants matter: the measures of lemma mining}

Kaliszyk and Urban~\cite{kaliszyk} rank the lemmas of a graph of inferences by how much is proved from them and how
much they need: the number of their recursive uses, the number of their recursive dependencies, the longest chain of
inferences below them, and PageRank, by which a lemma is important if important lemmas use it. Here the first two are
the numbers of constants that rest on a constant and that it rests on, the third is the height, and PageRank is
computed on the essential uses, with the damping $0.85$ of~\cite{kaliszyk}.

By both measures the first constants of the whole graph are those of the bottom of Lean: \lean{Eq} is the first by
both (2,131,659 constants rest on it), then \lean{Nat} by the one and \lean{outParam} by the other. Of the hundred
first constants by each measure, 34 are the same. Half of all PageRank lies on 1,421 constants. Of the proof's own
declarations, the structures \lean{Formalism.BasicNotions.Ranks} and \lean{Formalism.BasicNotions.D7} are the first
two by both measures; 283,942 and 264,210 constants rest on them.

A measure of the whole graph favours its bottom. The question that fits the strata is another.
Section~\ref{sec:strata} reads each stratum as standing on one constant, the one on which the largest number of its
constants stand directly (Table~\ref{tab:strata}). Table~\ref{tab:rank} asks where that constant stands among the
constants of its own height. By PageRank it is the first of its height in eight of the twelve strata, the second in
two, the third in one and the fifth in one. By the number of constants that rest on it, it is the first in two strata
and among the first eight in eight. So a measure that this paper did not use, and that weighs the whole graph and not
one step, picks at these heights the constants that the strata were read from. The agreement is in part built in: a
constant on which many constants stand directly has many essential uses pointing to it, and PageRank grows with
them. What the table adds is that, in eight strata, no other constant of the same height gathers more weight from the
whole graph above it. This supports the reading of the lower strata as steps of construction as far as the constants
named there go. It does not test the cuts between the strata.

\begin{table}[ht]\centering\small
\setlength{\tabcolsep}{4pt}
\begin{tabular}{l>{\raggedright\arraybackslash}p{4.3cm}rrrrr}
\toprule
 & & & constants & \multicolumn{2}{c}{rank among them by} & rank among\\
 & the constant the stratum stands on & height & of that height & PageRank & what rests on it & all, PageRank\\
\midrule
s1 & \texttt{Nat.\allowbreak inst\allowbreak At\allowbreak Least\allowbreak Two\allowbreak HAdd\allowbreak Of\allowbreak Nat} & 17 & 9,334 & 1 & 135 & 329 \\
s2 & \texttt{Lean.\allowbreak Omega.\allowbreak tidy\_\allowbreak sat} & 45 & 16,874 & 1 & 1 & 224 \\
s3 & \texttt{Fin.\allowbreak fintype} & 55 & 9,531 & 1 & 7 & 112 \\
s4 & \texttt{Complex.\allowbreak instSemiring} & 103 & 10,315 & 1 & 4 & 183 \\
s5 & \texttt{IsRegularLocalRing.\allowbreak inst\allowbreak Of\allowbreak Is\allowbreak Local\allowbreak Ring\allowbreak Of\allowbreak Is\allowbreak Domain\allowbreak Of\allowbreak Is\allowbreak Principal\allowbreak Ideal\allowbreak Ring} & 144 & 2,708 & 2 & 30 & 867 \\
s6 & \texttt{inst\allowbreak Comm\allowbreak CStar\allowbreak Algebra\allowbreak Complex} & 168 & 5,479 & 1 & 7 & 366 \\
s7 & \texttt{NumberField.\allowbreak RingOfIntegers.\allowbreak instIsDedekindDomain} & 187 & 2,908 & 1 & 5 & 355 \\
s8 & \texttt{PadicAlgCl.\allowbreak valued} & 236 & 2,207 & 1 & 11 & 1,133 \\
s9 & \texttt{MeasureTheory.\allowbreak Measure.\allowbreak is\allowbreak Mul\allowbreak Left\allowbreak Invariant\_\allowbreak eq\_\allowbreak smul} & 279 & 1,122 & 5 & 8 & 21,909 \\
s10 & \texttt{Complex.\allowbreak isAlgClosed} & 295 & 835 & 1 & 1 & 3,015 \\
s11 & \texttt{GlobalTheory.\allowbreak GalCut.\allowbreak InScope} & 353 & 523 & 3 & 68 & 25,538 \\
s12 & \texttt{UpperTheory.\allowbreak V.\allowbreak Grade\allowbreak Zero\allowbreak Interpolating\allowbreak Element.\allowbreak facts} & 398 & 51 & 2 & 2 & 118,186 \\
 
\bottomrule
\end{tabular}
\caption{The constant that each stratum stands on (Table~\ref{tab:strata}), by two measures of~\cite{kaliszyk}: its
rank among the constants of its own height, and its rank by PageRank among all 2,175,613 constants.}\label{tab:rank}
\end{table}

\subsection{Can the premises of a proof be learned from its statement?}

Premise selection asks which earlier facts the proof of a statement will use. Alama, Heskes, K\"uhlwein, Tsivtsivadze
and Urban learn it from the dependencies of proofs already made~\cite{premises}, and Kaliszyk and Urban find that
fast methods such as nearest neighbours, with features weighed by their rarity, can catch up with kernel
methods~\cite{mizar40}. The store holds what such learning needs, and
we ran one experiment of this kind, to see whether the dependencies of this proof can be learned at all.

A \emph{unit} is a theorem that its author declared, together with the constants that Lean generated for it; there
are 913,072, in the proof and in the libraries. Its \emph{features} are the declared constants that its statement
uses, its \emph{premises} the declared constants that its proof uses and its statement does not name; both are taken
from the essential uses. The 817,167 theorems of the proof that have both have 7.5 features and 17.1 premises on
average. A unit learns only from
units of smaller height, and only constants of smaller height can be its premises: the height is an order in which
the proof can be built. The neighbours of a unit are the units whose statements share features with it, a feature
weighing by the logarithm of its rarity; the $k$ nearest vote for their own premises and for themselves, each with
its weight. In outline this is the distance-weighted nearest neighbours of~\cite{mizar40}; the details are ours. For
5,000 theorems of the proof drawn at random, Table~\ref{tab:premises} gives the
share of a theorem's premises that is found among the first 10, 100 and 1,000 constants voted for.

\begin{table}[ht]\centering\small
\begin{tabular}{lrrr}
\toprule
premises found (\%) among the first & 10 & 100 & 1,000\\
\midrule
the 10 nearest neighbours & 13.5 & 42.0 & 47.6 \\
the 40 nearest neighbours & 13.0 & 42.3 & 63.3 \\
the 160 nearest neighbours & 12.8 & 38.2 & 72.5 \\
the constants that the most constants use & 3.0 & 17.0 & 42.6 \\
 
\bottomrule
\end{tabular}
\caption{Premise selection on the proof, by nearest neighbours: the share of a theorem's premises among the first
constants proposed, averaged over 5,000 theorems of the proof. The last row proposes, for every theorem, the constants
of smaller height that the most constants use.}\label{tab:premises}
\end{table}

Among the first hundred constants, ten or forty neighbours find about 42\,\% of the premises, where the list of the
most used constants finds 17\,\%; with 160 neighbours and a thousand constants they find 72.5\,\%. So a good part of the premises
of a theorem of this proof are premises of theorems that are stated with the same notions. We tried one method with
one weighting and tuned nothing. The numbers of~\cite{premises,mizar40} are for other libraries and for another
notion of premise (there, the facts a proof cannot do without, found by proving again; here, essential uses), and
cannot be set beside these.

\subsection{Other developments written with AI models}

Urban, and Bryant, Huerta y Munive, Kaliszyk and Urban, had coding agents formalize the general topology of Munkres'
textbook twice: in Megalodon~\cite{urbantopology} and in Isabelle/HOL~\cite{bryant}. Like the proof, these are large
developments whose text was written by AI models. We read their sources as they stood on 27 March and 3 April 2026.
An item is a named theorem or definition of the development; an item uses an earlier one when its name, or a notation
declared for it, occurs in its statement or proof. This is a reading of the text and not of a kernel, and what lies
below the developments (Megalodon's core library, Isabelle/HOL) is left out, as the libraries are left out when we
say ``the proof alone''. As a check: we count the 806 results that~\cite{bryant} report, and for the five theorems of
Table~3 of~\cite{urbantopology} between 36 and 133 used items, where that table prints 38 to 142 for an earlier state
of the file.

\begin{table}[ht]\centering\small
\begin{tabular}{lrrrr}
\toprule
 & this proof, with & the proof & topology in & topology in\\
 & its libraries & alone & Megalodon~\cite{urbantopology} & Isabelle/HOL~\cite{bryant}\\
\midrule
items & 2,175,613 & 1,945,519 & 3,965 & 1,010 \\
direct uses & 41,599,271 & 6,698,701 & 36,652 & 6,527 \\
pairs that depend & 44,093,977,395 & 708,771,372 & 187,577 & 16,400 \\
$P$ (\%) & 1.9 & 0.037 & 2.4 & 3.2 \\
rest on an item, mean & 20,267.4 & 364.3 & 47.3 & 16.2 \\
rest on an item, median & 65 & 56 & 8 & 4 \\
rest on an item, most & 2,131,659 & 283,942 & 2,345 & 504 \\
longest chain & 431 & 170 & 38 & 16 \\
 
\bottomrule
\end{tabular}
\caption{The proof, with and without the libraries below it (which people wrote), and two other developments written
with AI models, by the measures of~\cite{alama} and the longest chain. The proof is read from its compiled modules (every constant, the generated ones too; its direct uses are the
essential uses); the two topologies are read from their text (named theorems and definitions).}\label{tab:developments}
\end{table}

The three developments written with AI models, the proof alone and the two topologies, are alike in one respect. In
each, little rests on a typical item (the medians are 56, 8 and 4), and a few definitions carry a large part: 2,345 of the 3,965 items of the Megalodon development rest on its
definition of the real line, and half of the Isabelle development rests on its definition of a topology. They differ
in depth: the longest chain has 38 steps in Megalodon and 16 in Isabelle/HOL, where the proof alone has 170 and, with
Mathlib and Lean's core below it, 431. The comparison is rough, since the proof is read from the kernel's constants
and the two topologies from their text.

\section{Limits}\label{sec:limits}

\begin{itemize}\itemsep2pt
\item \emph{No check.} Nothing here verifies the proof. That a constant is a theorem means that the compiled module
records it as one. The checks are those of~\cite{blog,sutherland}.
\item \emph{The whole submission is drawn.} The picture, the strata, the clusters and the peaks are those of every
constant of the submission, and only 68\,\% of all constants lie below \lean{riemannHypothesis}. Of the 175,284
constants of the four highest clusters of the first rank, 121,415 lie below it (55\,\% of Sources, \cl{24}); of the
16,295 constants at height 348 or higher, 10,310 do.
\item \emph{The graph is the kernel's view.} Constants generated by Lean are 45\,\% of the proof's constants, and uses
include every instance the elaborator inserts. Height measures structure in the terms of Mathlib's hierarchy of type
classes. Another library would give other heights; the order of the steps should be more stable than their numbers.
\item \emph{Counts by others.} Others have counted what lies below the theorem. We find 1,483,147 constants below
\lean{riemannHypothesis} (Table~\ref{tab:store}). Schiller finds 1,478,219~\cite{schiller}. Zhuk reports 1,478,222
below the five final theorems, in an export that he counts as 1,484,733 declarations~\cite{zhuk}; the graph
of~\cite{sounkou}, built from the same export, has 1,468,418 declarations, the number that Sutherland's page gives
for one of the kernels~\cite{sutherland}. These numbers lie within about one per cent of each other and are not
equal. A count depends on which of the constants that Lean generates are counted, and on which links are followed:
our reader follows the constants named in the type and in the value of a constant, and nothing else. In the source we
count 1,060,641 declared constants (Table~\ref{tab:store}); Park counts 1,061,425 declarations~\cite{park}, and the
graph used in~\cite{askianakis} has 1,063,440. We have not traced these differences constant by constant.
\item \emph{The horizontal coordinate is a convention.} It follows directory and file names. Clusters in different
directories at the same step (such as \cl{6} and \cl{7}) are separated by the layout of the source, not by their
content.
\item \emph{The rule has parameters.} Appendix~\ref{app:sens} shows how the clusters depend on them. The bands are
firm; the count of blocks is not. The three cuts above height 277 are found by a second reading of the profile,
relative to its trend, and are less firm than the cuts below; the clusters of the second rank and of the thin top are small,
and their number moves with the numbers of the rule.
\item \emph{The readings are unreviewed.} What a constant says was read from the wording of its Lean statement by an
AI model. The proof's names are terse (\lean{D7}, \lean{HSp}, \lean{GA}), and a reading can be wrong. No mathematician
who knows the proof has reviewed them. Counts and names of constants are not affected by this. The strata above
height 347, the ninth stratum (heights 277 to 291), and the clusters of the second rank and of the thin top were
described from the names of their constants and from no more than the first 700 characters of the wording the
database keeps (it keeps up to 1,200). Of their constants only those whose statements the companion site explains were
read. Of the proof's these are 89 at height 348 or higher, among them the 14 statements of the last steps that stand
there, and 17 in clusters of the second rank, each read in the source; of Mathlib's, 65 in the two clusters of the
second rank that lie in the library. In the ninth stratum four constants of the library were read and none of the
proof's. The names of \st{11} and
of \cl{25}, \cl{27}, \cl{28} and \cl{30} to \cl{43} are provisional.
\item \emph{Names are not arguments.} Section~\ref{sec:outline} matches vocabulary and nothing more, and
Section~\ref{sec:steps} says what the last statements state, not why they hold. Names such as \lean{VWin} are the
proof's own, and their meaning is only what their definitions say.
\item \emph{Availability.} The submission was published without a licence~\cite{repo}. We therefore do not publish
the database, and the companion site is not public at the time of writing; the paper does not depend on it. This
paper gives counts, names of constants, and short quotations from~\cite{note}. To repeat the reading one needs the
compiled modules named in Section~\ref{sec:graph}, a program that lists for each constant the constants it uses, and
the rule of Section~\ref{sec:rule} with its numbers. The code of the rule and the profile of heights are not published
with this paper; they are available from the author on request.
\end{itemize}

\section*{Use of AI}

The database, the programs, the analysis and the text of this paper were produced with Claude, an AI model made by
Anthropic, at the direction of the author. The readings of Lean statements were written by the model. The
note~\cite{note} says that the proof and its outline were produced with Claude as well; the readings here are
therefore not independent of the vocabulary they describe. The author is responsible for the content of the paper.

\section*{Acknowledgements}

This paper is a reading of Levent Alp\"oge's work~\cite{note,sources} and would not exist without it, nor without the
Lean and Mathlib communities, who mirrored and compiled the submission and made the compiled modules public.

\appendix
\section{The rule with other numbers}\label{app:sens}

Table~\ref{tab:sens} changes one number of the rule at a time and compares the clusters of the first rank that are
found with those of the paper. Table~\ref{tab:senss} does the same for the strata as the profile itself cuts them, with
the standard deviation of the Gaussian and the ratio. Table~\ref{tab:sensl} does it for the reading of the profile
relative to its trend, which cuts the ninth of these strata (heights 277 to 431) again, and Table~\ref{tab:senst} for
the clusters of the
second rank and of the thin top.

\begin{table}[!ht]\centering\small
\begin{tabular}{lrrrr}
\toprule
setting & clusters & inside (\%) & found again & together (\%)\\
\midrule
the numbers used & 24 & 84.1 & 24 & 100 \\
Gaussian along the run: 4 columns & 28 & 77.6 & 17 & 75 \\
Gaussian along the run: 8 columns & 21 & 86.2 & 20 & 96 \\
Gaussian along the heights: 1 & 27 & 76.7 & 19 & 78 \\
Gaussian along the heights: 3 & 18 & 84.8 & 15 & 95 \\
ratio 2.0 & 35 & 78.8 & 20 & 75 \\
ratio 3.0 & 18 & 86.6 & 16 & 100 \\
floor 0.5 of the mean & 24 & 87.4 & 24 & 100 \\
floor 0.8 of the mean & 24 & 80.7 & 24 & 96 \\
least size 10,000 & 32 & 89.0 & 24 & 100 \\
least size 40,000 & 19 & 77.8 & 19 & 92 \\
 
\bottomrule
\end{tabular}
\caption{The clusters of the first rank with other numbers. The numbers used (Section~\ref{sec:rule}): a Gaussian of
6 columns along the run and 2 heights along the heights, ratio 2.5, floor 0.65 of the mean, least size 20,000.
``Inside'' is the share of all constants that lie in such a cluster. A cluster of the reference finding is ``found again'' (of 24) when a cluster of the variant shares more
than half of the constants of the two taken together. ``Together'' is the share of the clustered constants that
remain with the greater part of their cluster.}\label{tab:sens}
\end{table}

\begin{table}[!ht]\centering\small
\begin{tabular}{rlr>{\raggedright\arraybackslash}p{9.3cm}}
\toprule
width & ratio & strata & first heights of the strata above the lowest\\
\midrule
1 & 1.3 & 21 & 11, 25, 37, 42, 54, 67, 94, 100, 126, 134, 161, 186, 199, 223, 233, 249, 278, 293, 353, 429 \\
1 & 1.5 & 18 & 11, 25, 37, 42, 54, 67, 93, 126, 134, 161, 186, 223, 233, 249, 278, 293, 429 \\
1 & 2.0 & 9 & 42, 54, 66, 126, 161, 186, 223, 277 \\
2 & 1.3 & 10 & 39, 53, 66, 126, 160, 185, 222, 278, 292 \\
2 & 1.5 (used) & 9 & 39, 53, 66, 126, 160, 185, 222, 277 \\
2 & 2.0 & 8 & 39, 67, 126, 160, 185, 222, 277 \\
3 & 1.3 & 8 & 37, 66, 126, 159, 185, 223, 276 \\
3 & 1.5 & 8 & 37, 66, 126, 159, 185, 223, 276 \\
3 & 2.0 & 7 & 37, 66, 126, 185, 223, 276 \\
 
\bottomrule
\end{tabular}
\caption{The strata as the profile cuts them, with other numbers. ``Width'' is the standard deviation of the Gaussian,
in heights; ``(used)'' marks the setting of the paper. Two cuts count as the same cut when they lie within three
heights of each other.}\label{tab:senss}
\end{table}

\begin{table}[!ht]\centering\small
\begin{tabular}{rlr>{\raggedright\arraybackslash}p{7.2cm}}
\toprule
width & width of the trend & ratio & cuts above height 280\\
\midrule
2 & 15 & 1.5 & 293, 347, 386, 422 \\
2 & 20 (used) & 1.5 & 292, 347, 386, 422 \\
2 & 25 (used) & 1.5 & 292, 348, 386 \\
2 & 30 (used) & 1.5 & 292, 348, 387 \\
2 & 40 & 1.5 & 348, 388 \\
2 & 20 & 1.3 & 292, 347, 386, 422 \\
2 & 25 & 1.3 & 292, 348, 386, 428 \\
2 & 30 & 1.3 & 292, 348, 387, 428 \\
2 & 20 & 2.0 & 292, 347 \\
2 & 25 & 2.0 & 348, 386 \\
2 & 30 & 2.0 & 387 \\
1.5 & 20 & 1.5 & 293, 347, 386, 428 \\
1.5 & 25 & 1.5 & 293, 347, 386, 428 \\
1.5 & 30 & 1.5 & 293, 347, 387, 428 \\
2.5 & 20 & 1.5 & 292, 347, 386 \\
2.5 & 25 & 1.5 & 348, 386 \\
2.5 & 30 & 1.5 & 348, 387 \\
 
\bottomrule
\end{tabular}
\caption{The ninth stratum of the first reading (heights 277 to 431) cut again: the profile read relative to its
trend, with other numbers. ``Width'' and ``width
of the trend'' are the standard deviations of the two Gaussians, in heights; ``(used)'' marks the three settings in
which a cut must show to be kept. The cuts near 348 and 386 show in 16 of the 17 settings and the cut near 292 in 12.
A further cut, at 422 or 428, shows in 8 settings and in one of the three that are used.}\label{tab:sensl}
\end{table}

\begin{table}[!ht]\centering\small
\begin{tabular}{lrr}
\toprule
setting & clusters & constants inside\\
\midrule
second rank: least size 500 & 23 & 152,973 \\
second rank: least size 1,000 & 17 & 149,577 \\
second rank: least size 2,000 (used) & 15 & 146,793 \\
second rank: least size 5,000 & 11 & 130,926 \\
second rank: least size 10,000 & 8 & 106,923 \\
\midrule
thin top: the numbers used & 7 & 14,523 \\
thin top: the top from height 345 & 6 & 16,036 \\
thin top: the top from height 347 & 6 & 15,034 \\
thin top: the top from height 350 & 6 & 13,402 \\
thin top: least size 75 & 7 & 14,523 \\
thin top: least size 300 & 5 & 14,052 \\
thin top: floor 0.5 of the top's mean & 6 & 14,640 \\
thin top: floor 0.8 of the top's mean & 7 & 14,377 \\
thin top: ratio 2.0 & 9 & 14,523 \\
thin top: ratio 3.0 & 5 & 14,523 \\
 
\bottomrule
\end{tabular}
\caption{The clusters of the second rank with other least sizes (the modes are the same; only which of them are kept
changes), and the clusters of the thin top with other numbers. The numbers used for the thin top
(Section~\ref{sec:rule}) are: from height 348, least size 150, floor at 0.65 times the mean count of a cell from that
height up, ratio 2.5. The least size of the thin top follows its first height: it is the same share of the constants
from that height up.}\label{tab:senst}
\end{table}

\clearpage
\section{What each cluster stands on}\label{app:stands}

Table~\ref{tab:stands} names, for each cluster of the first rank, what it most stands on and its most used notion;
Table~\ref{tab:standsmore} does the same for the clusters of the second rank and of the thin top. A notion is listed
only among the constants below the theorem.

\begin{table}[!ht]\centering\scriptsize
\setlength{\tabcolsep}{3pt}\renewcommand{\arraystretch}{0.9}
\begin{tabular}{@{}l>{\raggedright}p{6.0cm}rr>{\raggedright}p{5.8cm}r@{}}
\toprule
 & stands most on (outside the cluster) & at & count & most used notion & used by\tabularnewline
\midrule
c1 & \texttt{two\_\allowbreak ne\_\allowbreak zero} & 6 & 5,589 & \texttt{GlobalTheory.\allowbreak Mem.\allowbreak Base} & 14,300 \\
 & \texttt{pow\_\allowbreak ne\_\allowbreak zero} & 7 & 5,587 &  &  \\
\addlinespace[1pt]
c2 & \texttt{Field.\allowbreak toSemifield} & 44 & 240 & \texttt{Eq} & 1,561,248 \\
 & \texttt{Semifield.\allowbreak toDivisionSemiring} & 44 & 204 &  &  \\
\addlinespace[1pt]
c3 & \texttt{Lean.\allowbreak Omega.\allowbreak tidy\_\allowbreak sat} & 45 & 37,654 & \texttt{GlobalTheory.\allowbreak Indefinite\allowbreak Row\allowbreak Side\allowbreak Full\allowbreak Hecke.\allowbreak WeilTensorModels.\allowbreak Base} & 9,134 \\
 & \texttt{Lean.\allowbreak Omega.\allowbreak LinearCombo.\allowbreak coordinate\_\allowbreak eval\_\allowbreak 0} & 45 & 28,015 &  &  \\
\addlinespace[1pt]
c4 & \texttt{Lean.\allowbreak Omega.\allowbreak tidy\_\allowbreak sat} & 45 & 43,340 & \texttt{Formalism.\allowbreak BasicNotions.\allowbreak CMData.\allowbreak sig} & 39,129 \\
 & \texttt{Lean.\allowbreak Omega.\allowbreak LinearCombo.\allowbreak coordinate\_\allowbreak eval\_\allowbreak 0} & 45 & 32,005 &  &  \\
\addlinespace[1pt]
c5 & \texttt{Finset.\allowbreak mem\_\allowbreak univ} & 55 & 492 & \texttt{ReciprocityTheory.\allowbreak ChartRestriction.\allowbreak G.\allowbreak Geo.\allowbreak Tor.\allowbreak Host} & 49,095 \\
 & \texttt{Fin.\allowbreak fintype} & 55 & 387 &  &  \\
\addlinespace[1pt]
c6 & \texttt{Complex.\allowbreak instSemiring} & 103 & 6,495 & \texttt{Formalism.\allowbreak BasicNotions.\allowbreak HSpace.\allowbreak gram} & 33,627 \\
 & \texttt{Complex.\allowbreak instField} & 111 & 5,654 &  &  \\
\addlinespace[1pt]
c7 & \texttt{Complex.\allowbreak instAddCommMonoid} & 104 & 1,469 & \texttt{ReciprocityTheory.\allowbreak ChartRestriction.\allowbreak G.\allowbreak Semi.\allowbreak LB.\allowbreak Gen.\allowbreak IsGen} & 11,326 \\
 & \texttt{Complex.\allowbreak instSemiring} & 103 & 1,451 &  &  \\
\addlinespace[1pt]
c8 & \texttt{Complex.\allowbreak instAddCommMonoid} & 104 & 615 & \texttt{ReciprocityTheory.\allowbreak ChartRestriction.\allowbreak G.\allowbreak Geo.\allowbreak Tor.\allowbreak Sp} & 85,625 \\
 & \texttt{Complex.\allowbreak instSemiring} & 103 & 598 &  &  \\
\addlinespace[1pt]
c9 & \texttt{Int.\allowbreak Internal.\allowbreak Linear.\allowbreak le\_\allowbreak norm\_\allowbreak expr} & 49 & 245 & \texttt{Matrix.\allowbreak GeneralLinearGroup} & 148,625 \\
 & \texttt{Lean.\allowbreak Omega.\allowbreak tidy\_\allowbreak sat} & 45 & 172 &  &  \\
\addlinespace[1pt]
c10 & \texttt{IsRegularLocalRing.\allowbreak inst\allowbreak Of\allowbreak Is\allowbreak Local\allowbreak Ring\allowbreak Of\allowbreak Is\allowbreak Domain\allowbreak Of\allowbreak Is\allowbreak Principal\allowbreak Ideal\allowbreak Ring} & 144 & 3,969 & \texttt{GlobalTheory.\allowbreak Indefinite\allowbreak Row\allowbreak Side\allowbreak Full\allowbreak Hecke.\allowbreak WeilTensorModels.\allowbreak Pl} & 9,248 \\
 & \texttt{NumberField.\allowbreak inst\allowbreak Comm\allowbreak Ring\allowbreak Ring\allowbreak Of\allowbreak Integers} & 144 & 1,353 &  &  \\
\addlinespace[1pt]
c11 & \texttt{IsRegularLocalRing.\allowbreak inst\allowbreak Of\allowbreak Is\allowbreak Local\allowbreak Ring\allowbreak Of\allowbreak Is\allowbreak Domain\allowbreak Of\allowbreak Is\allowbreak Principal\allowbreak Ideal\allowbreak Ring} & 144 & 2,692 & \texttt{Formalism.\allowbreak ConjugateSelfDual.\allowbreak IsPlaceOver} & 12,668 \\
 & \texttt{NumberField.\allowbreak inst\allowbreak Comm\allowbreak Ring\allowbreak Ring\allowbreak Of\allowbreak Integers} & 144 & 686 &  &  \\
\addlinespace[1pt]
c12 & \texttt{inst\allowbreak Comm\allowbreak CStar\allowbreak Algebra\allowbreak Complex} & 168 & 4,336 & \texttt{GlobalTheory.\allowbreak FinPl.\allowbreak Pl} & 4,396 \\
 & \texttt{Formalism.\allowbreak HC.\allowbreak HostRaw.\allowbreak F} & 165 & 2,509 &  &  \\
\addlinespace[1pt]
c13 & \texttt{inst\allowbreak Comm\allowbreak CStar\allowbreak Algebra\allowbreak Complex} & 168 & 2,380 & \texttt{GlobalTheory.\allowbreak UnitaryBC.\allowbreak IsSplitAt} & 2,559 \\
 & \texttt{Formalism.\allowbreak HC.\allowbreak HostRaw.\allowbreak F} & 165 & 1,227 &  &  \\
\addlinespace[1pt]
c14 & \texttt{inst\allowbreak Comm\allowbreak CStar\allowbreak Algebra\allowbreak Complex} & 168 & 6,193 & \texttt{Formalism.\allowbreak ConjugateSelfDual.\allowbreak Qbar} & 10,989 \\
 & \texttt{Complex.\allowbreak instRCLike} & 162 & 1,436 &  &  \\
\addlinespace[1pt]
c15 & \texttt{inst\allowbreak Comm\allowbreak CStar\allowbreak Algebra\allowbreak Complex} & 168 & 5,173 & \texttt{Formalism.\allowbreak HC.\allowbreak HostRaw.\allowbreak F} & 97,656 \\
 & \texttt{IsRegularLocalRing.\allowbreak inst\allowbreak Of\allowbreak Is\allowbreak Local\allowbreak Ring\allowbreak Of\allowbreak Is\allowbreak Domain\allowbreak Of\allowbreak Is\allowbreak Principal\allowbreak Ideal\allowbreak Ring} & 144 & 1,990 &  &  \\
\addlinespace[1pt]
c16 & \texttt{NumberField.\allowbreak RingOfIntegers.\allowbreak instIsDedekindDomain} & 187 & 3,141 & \texttt{GlobalTheory.\allowbreak Indefinite\allowbreak Row\allowbreak Side\allowbreak Full\allowbreak Hecke.\allowbreak WeilTensorModels.\allowbreak AE} & 22,702 \\
 & \texttt{NumberField.\allowbreak instAlgebraAdeleRing} & 202 & 1,717 &  &  \\
\addlinespace[1pt]
c17 & \texttt{NumberField.\allowbreak RingOfIntegers.\allowbreak instIsDedekindDomain} & 187 & 2,014 & \texttt{UpperTheory.\allowbreak ConvolutionTheory.\allowbreak R2.\allowbreak A} & 3,259 \\
 & \texttt{NumberField.\allowbreak instAlgebraAdeleRing} & 202 & 1,023 &  &  \\
\addlinespace[1pt]
c18 & \texttt{NumberField.\allowbreak RingOfIntegers.\allowbreak instIsDedekindDomain} & 187 & 2,766 & \texttt{Formalism.\allowbreak MainNotions.\allowbreak GlobalTheoryTheory.\allowbreak GenusMassVolumes.\allowbreak AF} & 95,777 \\
 & \texttt{IsDedekindDomain.\allowbreak FiniteAdeleRing.\allowbreak instAlgebra} & 194 & 1,098 &  &  \\
\addlinespace[1pt]
c19 & \texttt{PadicAlgCl.\allowbreak valued} & 236 & 493 & \texttt{GlobalTheory.\allowbreak FlagBundle.\allowbreak ratOf} & 482 \\
 & \texttt{AlgebraicGeometry.\allowbreak IsFinite.\allowbreak inst\allowbreak Of\allowbreak Is\allowbreak Closed\allowbreak Immersion} & 222 & 262 &  &  \\
\addlinespace[1pt]
c20 & \texttt{MeasureTheory.\allowbreak integral} & 249 & 390 & \texttt{Formalism.\allowbreak Per.\allowbreak OC} & 2,041 \\
 & \texttt{NumberField.\allowbreak instAlgebraAdeleRing} & 202 & 273 &  &  \\
\addlinespace[1pt]
c21 & \texttt{Complex.\allowbreak isAlgClosed} & 295 & 1,039 & \texttt{GlobalTheory.\allowbreak MixModel.\allowbreak HypDec} & 3,187 \\
 & \texttt{Formalism.\allowbreak BasicNotions.\allowbreak TH.\allowbreak HSp} & 307 & 779 &  &  \\
\addlinespace[1pt]
c22 & \texttt{Complex.\allowbreak isAlgClosed} & 295 & 500 & \texttt{GlobalTheory.\allowbreak UnitaryBC.\allowbreak UA} & 4,235 \\
 & \texttt{Formalism.\allowbreak BasicNotions.\allowbreak TH.\allowbreak HSp} & 307 & 485 &  &  \\
\addlinespace[1pt]
c23 & \texttt{Complex.\allowbreak isAlgClosed} & 295 & 377 & \texttt{UpperTheory.\allowbreak ConvolutionTheory.\allowbreak C.\allowbreak LL} & 1,013 \\
 & \texttt{Formalism.\allowbreak BasicNotions.\allowbreak TH.\allowbreak HSp} & 307 & 210 &  &  \\
\addlinespace[1pt]
c24 & \texttt{Formalism.\allowbreak MainNotions.\allowbreak S.\allowbreak VS} & 308 & 457 & \texttt{Formalism.\allowbreak BasicNotions.\allowbreak Host.\allowbreak cmStar} & 74,075 \\
 & \texttt{DirichletCharacter.\allowbreak LFunction} & 305 & 50 &  &  \\
 
\bottomrule
\end{tabular}
\caption{For each cluster of the first rank: the two constants outside it on which the largest numbers of its
constants stand directly, with their height and the count, and the definition of the cluster that is used by the
largest number of constants.}\label{tab:stands}
\end{table}

\begin{table}[!ht]\centering\scriptsize
\setlength{\tabcolsep}{3pt}\renewcommand{\arraystretch}{0.9}
\begin{tabular}{@{}l>{\raggedright}p{6.0cm}rr>{\raggedright}p{5.8cm}r@{}}
\toprule
 & stands most on (outside the cluster) & at & count & most used notion & used by\tabularnewline
\midrule
c25 & \texttt{Fin.\allowbreak fintype} & 55 & 544 & \texttt{Formalism.\allowbreak MainNotions.\allowbreak G.\allowbreak numSeg} & 1,687 \\
 & \texttt{Finset.\allowbreak mem\_\allowbreak filter} & 54 & 432 &  &  \\
\addlinespace[1pt]
c26 & \texttt{Complex.\allowbreak instSemiring} & 103 & 498 & \texttt{GlobalTheory.\allowbreak ShFam.\allowbreak FlagCpt} & 831 \\
 & \texttt{Complex.\allowbreak instField} & 111 & 448 &  &  \\
\addlinespace[1pt]
c27 & \texttt{NumberField.\allowbreak RingOfIntegers.\allowbreak instAlgebra\_\allowbreak 1} & 148 & 722 & \texttt{Formalism.\allowbreak L2.\allowbreak DIV.\allowbreak Pl} & 17,545 \\
 & \texttt{NumberField.\allowbreak inst\allowbreak Comm\allowbreak Ring\allowbreak Ring\allowbreak Of\allowbreak Integers} & 144 & 617 &  &  \\
\addlinespace[1pt]
c28 & \texttt{IsBoundedSMul.\allowbreak to\allowbreak Uniform\allowbreak Continuous\allowbreak Const\allowbreak SMul} & 150 & 80 & \texttt{AlgebraicGeometry.\allowbreak Spec} & 58,903 \\
 & \texttt{MetricSpace.\allowbreak toEMetricSpace} & 151 & 33 &  &  \\
\addlinespace[1pt]
c29 & \texttt{NumberField.\allowbreak RingOfIntegers.\allowbreak instIsDedekindDomain} & 187 & 519 & \texttt{GlobalTheory.\allowbreak ThK.\allowbreak Dbl.\allowbreak G2} & 1,862 \\
 & \texttt{NumberField.\allowbreak instAlgebraAdeleRing} & 202 & 369 &  &  \\
\addlinespace[1pt]
c30 & \texttt{SeminormedAddCommGroup.\allowbreak to\allowbreak Is\allowbreak Topological\allowbreak Add\allowbreak Group} & 162 & 28 & \texttt{NumberField.\allowbreak AdeleRing} & 62,543 \\
 & \texttt{UniformSpace.\allowbreak Completion.\allowbreak inst\allowbreak Normed\allowbreak Field\allowbreak Of\allowbreak Completable\allowbreak Top\allowbreak Field} & 172 & 18 &  &  \\
\addlinespace[1pt]
c31 & \texttt{PadicAlgCl.\allowbreak valued} & 236 & 213 & \texttt{GlobalTheory.\allowbreak ProjVar.\allowbreak Var.\allowbreak Fn} & 2,482 \\
 & \texttt{MeasureTheory.\allowbreak integral} & 249 & 165 &  &  \\
\addlinespace[1pt]
c32 & \texttt{PadicAlgCl.\allowbreak valued} & 236 & 749 & \texttt{Formalism.\allowbreak MainNotions.\allowbreak TaylorLogMetric.\allowbreak lamC} & 892 \\
 & \texttt{PadicComplex} & 237 & 569 &  &  \\
\addlinespace[1pt]
c33 & \texttt{MeasureTheory.\allowbreak integral} & 249 & 175 & \texttt{Formalism.\allowbreak MainNotions.\allowbreak Gaps.\allowbreak EtaleWeightGaps.\allowbreak Frac0} & 683 \\
 & \texttt{MeasureTheory.\allowbreak integral\_\allowbreak const\_\allowbreak mul} & 253 & 22 &  &  \\
\addlinespace[1pt]
c34 & \texttt{MeasureTheory.\allowbreak integral} & 249 & 350 & \texttt{Formalism.\allowbreak BasicNotions.\allowbreak Loc.\allowbreak FinExt} & 11,142 \\
 & \texttt{measure\allowbreak Space\allowbreak Of\allowbreak Inner\allowbreak Product\allowbreak Space} & 241 & 228 &  &  \\
\addlinespace[1pt]
c35 & \texttt{Formalism.\allowbreak L2.\allowbreak Theta.\allowbreak GA} & 309 & 226 & \texttt{GlobalTheory.\allowbreak Mem.\allowbreak Base.\allowbreak fields} & 5,989 \\
 & \texttt{Formalism.\allowbreak BasicNotions.\allowbreak TH.\allowbreak HSp} & 307 & 155 &  &  \\
\addlinespace[1pt]
c36 & \texttt{Complex.\allowbreak isAlgClosed} & 295 & 203 & \texttt{Formalism.\allowbreak AUTREP.\allowbreak GAf} & 2,739 \\
 & \texttt{Formalism.\allowbreak BasicNotions.\allowbreak TH.\allowbreak HSp} & 307 & 88 &  &  \\
\addlinespace[1pt]
c37 & \texttt{Formalism.\allowbreak BasicNotions.\allowbreak D7.\allowbreak sp} & 307 & 78 & \texttt{Formalism.\allowbreak MainNotions.\allowbreak S.\allowbreak VS} & 7,788 \\
 & \texttt{Formalism.\allowbreak BasicNotions.\allowbreak Host.\allowbreak cmStar} & 306 & 68 &  &  \\
\addlinespace[1pt]
c38 & \texttt{Complex.\allowbreak isAlgClosed} & 295 & 205 & \texttt{GroundTheory.\allowbreak Automorphic.\allowbreak AutomorphicForm.\allowbreak cuspForms} & 755 \\
 & \texttt{ReciprocityTheory.\allowbreak ChartRestriction.\allowbreak G.\allowbreak Geo.\allowbreak fibreFinite} & 297 & 22 &  &  \\
\addlinespace[1pt]
c39 & \texttt{Complex.\allowbreak isAlgClosed} & 295 & 61 & \texttt{ReciprocityTheory.\allowbreak ChartRestriction.\allowbreak G.\allowbreak FD.\allowbreak herm} & 2,764 \\
 & \texttt{NumberField.\allowbreak IsCMField.\allowbreak complex\allowbreak Embedding\_\allowbreak complex\allowbreak Conj} & 304 & 38 &  &  \\
\addlinespace[1pt]
c40 & \texttt{GlobalTheory.\allowbreak T.\allowbreak weil\allowbreak Action\_\allowbreak lift\allowbreak Pair\_\allowbreak step\allowbreak Vector\_\allowbreak inv\allowbreak Level\allowbreak Char} & 362 & 16 & \texttt{GlobalTheory.\allowbreak CompHS.\allowbreak space} & 152 \\
 & \texttt{Formalism.\allowbreak BasicNotions.\allowbreak Examples$_2$.\allowbreak H0} & 353 & 15 &  &  \\
\addlinespace[1pt]
c41 & \texttt{GlobalTheory.\allowbreak GalCut.\allowbreak InScope} & 353 & 43 & \texttt{GlobalTheory.\allowbreak GalOfCusp.\allowbreak quadChar} & 272 \\
 & \texttt{GlobalTheory.\allowbreak Published.\allowbreak chebotarevDegreeOne'} & 361 & 39 &  &  \\
\addlinespace[1pt]
c42 & \texttt{Formalism.\allowbreak HC.\allowbreak D7.\allowbreak hostAx} & 347 & 2 & \texttt{Formalism.\allowbreak BasicNotions.\allowbreak Examples$_2$.\allowbreak H0} & 157 \\
 & \texttt{Formalism.\allowbreak L2.\allowbreak GlobalTheoryTheory.\allowbreak Loss.\allowbreak firstHyp\_\allowbreak at} & 347 & 2 &  &  \\
\addlinespace[1pt]
c43 & \texttt{Formalism.\allowbreak L2.\allowbreak SG.\allowbreak TermTieOf.\allowbreak termTieOf} & 347 & 16 & \texttt{Formalism.\allowbreak L2.\allowbreak SG.\allowbreak LoopsTies.\allowbreak aOfW} & 15 \\
 & \texttt{Formalism.\allowbreak L2.\allowbreak SG.\allowbreak ThmSOwn.\allowbreak concEv\_\allowbreak of\_\allowbreak sel} & 347 & 4 &  &  \\
\addlinespace[1pt]
c44 & \texttt{Formalism.\allowbreak HC.\allowbreak EvenGrp.\allowbreak host} & 347 & 8 & \texttt{GroundTheory.\allowbreak Automorphic.\allowbreak AutomorphicForm.\allowbreak gkModuleCusp} & 125 \\
 & \texttt{GroundTheory.\allowbreak Automorphic.\allowbreak AutomorphicForm.\allowbreak mem\_\allowbreak cuspForms\_\allowbreak uAction} & 347 & 6 &  &  \\
\addlinespace[1pt]
c45 & \texttt{GlobalTheory.\allowbreak Published.\allowbreak chebotarevDegreeOne'} & 361 & 3 & \texttt{GroundTheory.\allowbreak ProfCoh.\allowbreak brauerLocal} & 55 \\
 & \texttt{GroundTheory.\allowbreak ProfCoh.\allowbreak limit\allowbreak Cohomology\allowbreak Hom\_\allowbreak level\allowbreak Infl} & 348 & 2 &  &  \\
\addlinespace[1pt]
c46 & \texttt{UpperTheory.\allowbreak Zero.\allowbreak LLC.\allowbreak recTExists} & 400 & 22 & \texttt{UpperTheory.\allowbreak V.\allowbreak Kum.\allowbreak artCl} & 24 \\
 & \texttt{UpperTheory.\allowbreak V.\allowbreak Fr.\allowbreak gd\_\allowbreak ex} & 405 & 4 &  &  \\
 
\bottomrule
\end{tabular}
\caption{As Table~\ref{tab:stands}, for the clusters of the second rank (\cl{25} to \cl{39}) and of the thin top
(\cl{40} to \cl{46}): the two constants outside each cluster on which most of its constants stand directly, with
height and count, and its most used definition.}\label{tab:standsmore}
\end{table}


\clearpage

\begin{thebibliography}{99}\small

\bibitem{note} L.~Alp\"oge, untitled note announcing a proof of the Riemann hypothesis, 20 November 2026,
\url{https://alpo.ge/remark.pdf}, accessed 26 November 2026.

\bibitem{sources} L.~Alp\"oge, untitled source archive of the Lean~4 formalization, in fourteen parts,
\url{https://alpo.ge/lean.tar.gz.part01} to \url{https://alpo.ge/lean.tar.gz.part14}, 20 November 2026, accessed
26 November 2026.

\bibitem{repo} {\raggedright Lean community (leanprover-community), \emph{riemann-hypothesis}: Lean formalization of
the Riemann Hypothesis (Alp\"oge, 2026-11-20), \url{https://github.com/leanprover-community/riemann-hypothesis},
accessed 26 November 2026. The unmodified submission is commit
\texttt{40e56bab026552e089d7afcfeff08d2defb9c005}, kept on the branch \texttt{original}. The cache of compiled modules
was built for commit \texttt{e50d09817ad81469f737e8f637561e6ccf86c670} of the branch \texttt{alpoge}, which adds to
the submission a file of its five statements, build settings and notes, and leaves the submission's Lean files
unchanged. Since 25 November 2026
the branch \texttt{main} holds a condensed rewrite of the proof, based on~\cite{grhlean}.\par}

\bibitem{blog} Lean Focused Research Organization and Mathlib Initiative, Lean verification of the Riemann
Hypothesis, joint statement, 21 November 2026,
\url{https://leanprover-community.github.io/blog/posts/riemann-hypothesis/}, accessed 26 November 2026.

\bibitem{sutherland} A.~V.~Sutherland, RH Lean proof: verification files, \url{https://math.mit.edu/~drew/grh/},
version of 25 November 2026, accessed 26 November 2026. The page was last updated on 27 November 2026, with further
checks (looked at again on 9 December 2026).

\bibitem{naskrecki} B.~Naskr\k{e}cki, \emph{riemann-rev}: status dashboard, guide and map of the formal proof of the
Riemann hypothesis announced by Levent Alp\"oge, \url{https://github.com/nasqret/riemann-rev}, created 21 November
2026, with the guide ``The proof of the Riemann hypothesis announced by L.~Alp\"oge. Its architecture'',
\url{https://nasqret.github.io/riemann-rev/guide/proof-guide.pdf}, accessed 26 November 2026. On 9 December 2026 the
repository lists this guide among earlier materials that a longer write-up of the project supersedes (edition~40,
5 December 2026).

\bibitem{zhang} R.~Zhang, A preliminary note on Alp\"oge's proposed proof of the generalized Riemann hypothesis,
22 November 2026, \url{https://www.ihes.fr/~rzhang/files/GRH\%20note.pdf}, accessed 26 November 2026. Also deposited
at Hexagon, hexagon:2611.00809 (21 November 2026).

\bibitem{rubinstein} Claude Fable~5.2, Codex Astra~6.2 and Gemini Carbon, at the behest of M.~O.~Rubinstein, The
Alp\"oge--Claude proof of the Riemann hypothesis explained for the Riemann zeta function, working draft, version~2,
22 November 2026 (version~1, 21 November 2026), \url{https://www.math.uwaterloo.ca/~mrubinst/alpoge_claude_grh/},
accessed 26 November 2026. On 9 December 2026 the page gives version~2 as revised on that day. A version was deposited
at Hexagon by M.~O.~Rubinstein, hexagon:2611.00832 (23 November 2026).

\bibitem{grhlean} L.~Sernau, with colleagues at Anthropic and Claude, \emph{grh-lean}: GRH for Dirichlet
$L$-functions, in Lean~4, \url{https://github.com/lsernau/grh-lean},
25 November 2026, accessed 26 November 2026.

\bibitem{takreview} K.~Takamatsu, The first week of research on the Lean proof of the Riemann Hypothesis: a review of
preprints, 20--26 November 2026, Zenodo, 26 November 2026, \url{https://doi.org/10.5281/zenodo.24557728}.

\bibitem{banks} W.~D.~Banks, The Alp\"oge--Claude proof of the Riemann hypothesis, arXiv:2612.09198, 5 December 2026.

\bibitem{liu} B.~Liu, On a complete written proof of the Generalized Riemann Hypothesis for Dirichlet
$L$-functions, arXiv:2611.38136, 27 November 2026 (version~2, 1 December 2026).

\bibitem{jaswal} M.~Jaswal, The Riemann hypothesis for Dirichlet $L$-functions [after Levent Alp\"oge], Hexagon,
hexagon:2611.00799, 21 November 2026 (version~2, 25 November 2026), \url{https://hexagonmath.org/abs/2611.00799}.

\bibitem{zhuk} I.~Zhuk, Mathematical blueprint and 240-declaration kernel index for the Alp\"oge--Claude Lean~4 proof
of the Riemann hypothesis, Hexagon, hexagon:2611.01031, 25 November 2026,
\url{https://hexagonmath.org/abs/2611.01031}.

\bibitem{gifford} M.~Gifford, Anatomy of the Alp\"oge--Claude proof of the Riemann Hypothesis: a verified dependency
map and computational guide, Zenodo, 25 November 2026, \url{https://doi.org/10.5281/zenodo.24519970}.

\bibitem{park} G.~Park, Full-archive AST stratification, pinned Mathlib boundary audit, and deep hub decompilation of
the 17.37M-line Alp\"oge--Claude Riemann hypothesis formalization, Hexagon, hexagon:2611.00881, 23 November 2026,
\url{https://hexagonmath.org/abs/2611.00881}.

\bibitem{sounkou} {\raggedright sounkou-bioinfo (the name of the account; the page names no author),
\emph{rh-claude-alpoge-graphs}: Dependency graph of the compiled Lean proof of the Riemann Hypothesis (Alp\"oge, Nov
2026), testing Nielsen's vacuity claim, \url{https://github.com/sounkou-bioinfo/rh-claude-alpoge-graphs}, 22 to
25 November 2026, accessed 9 December 2026.\par}

\bibitem{schiller} E.~Schiller, Does a trivially true predicate invalidate a kernel-checked proof? An independent
build and dependency audit of the Alp\"oge Lean archive for the Riemann Hypothesis, arXiv:2611.37492, 27 November
2026; also Zenodo, 25 November 2026, \url{https://doi.org/10.5281/zenodo.24543750}.

\bibitem{kadlec} R.~Kadlec, Five-checker machine-verified results on Alp\"oge's Riemann hypothesis architecture:
sphere-free Behrend sets, positive $L$-function windows, sub-polynomial barriers, and structural decompression,
Hexagon, hexagon:2611.01152, version~2, first deposited on 27 November 2026,
\url{https://hexagonmath.org/abs/2611.01152}.

\bibitem{takamatsua} K.~Takamatsu, K.~Murakami, S.~Matsumoto and twelve others, ``Not used elsewhere'' is not
``unused'' in a Lean formalization of the Riemann Hypothesis: reverse lookup against the compiled index, based on
eduinformatics, arXiv:2611.37167, 27 November 2026.

\bibitem{takamatsub} K.~Takamatsu, K.~Murakami, S.~Matsumoto and twelve others, Pruned or rewritten? Tracing
declarations across three versions of a 17-million-line Lean proof of the Riemann Hypothesis, based on
eduinformatics, arXiv:2611.38669, 28 November 2026 (version~2, 1 December 2026).

\bibitem{treemap} {\raggedright The Lean proof of the Riemann Hypothesis: a treemap, web page published under the
account name pengowray, with no author and no date given,
\url{https://pengowray.github.io/riemann-zeta-proof-visualizer/}, accessed 9 December 2026.\par}

\bibitem{hassanat} A.~B.~Hassanat, The Riemann Proof Atlas: organising a distributed human audit of a Lean~4
development that targets Mathlib's Riemann hypothesis, arXiv:2612.08225, 4 December 2026.

\bibitem{askianakis} L.~Askianakis, Recombining earlier mathematics in an AI-assisted proof: the Alp\"oge--Claude Lean
proof of the Riemann hypothesis, arXiv:2612.00887, 1 December 2026.

\bibitem{riemann} B.~Riemann, Ueber die Anzahl der Primzahlen unter einer gegebenen Gr\"osse, Monatsberichte der
Berliner Akademie, November 1859, 671--680.

\bibitem{vonkoch} H.~von Koch, Sur la distribution des nombres premiers, Acta Math.\ 24 (1901), 159--182.

\bibitem{schoenfeld} L.~Schoenfeld, Sharper bounds for the Chebyshev functions $\theta(x)$ and $\psi(x)$.~II,
Math.\ Comp.\ 30 (1976), 337--360.

\bibitem{stepanov} S.~A.~Stepanov, On the number of points of a hyperelliptic curve over a finite prime field,
Izv.\ Akad.\ Nauk SSSR Ser.\ Mat.\ 33 (1969), 1171--1181.

\bibitem{bombieri} E.~Bombieri, Counting points on curves over finite fields (d'apr\`es S.~A.~Stepanov), in:
S\'eminaire Bourbaki, vol.\ 1972/73, Exp.~430, Lecture Notes in Mathematics 383, Springer, 1974, 234--241.

\bibitem{lean4} L.~de Moura and S.~Ullrich, The Lean~4 theorem prover and programming language, in: Automated
Deduction -- CADE~28, Lecture Notes in Computer Science 12699, Springer, 2021, 625--635.

\bibitem{mathlib} The mathlib Community, The Lean mathematical library, in: Proceedings of the 9th ACM SIGPLAN
International Conference on Certified Programs and Proofs (CPP 2020), ACM, 2020, 367--381.

\bibitem{aho} A.~V.~Aho, M.~R.~Garey and J.~D.~Ullman, The transitive reduction of a directed graph, SIAM J.\
Comput.\ 1 (1972), 131--137.

\bibitem{tomato} F.~Chazal, L.~J.~Guibas, S.~Y.~Oudot and P.~Skraba, Persistence-based clustering in Riemannian
manifolds, J.\ ACM 60 (2013), no.~6, Article~41.

\bibitem{persistence} H.~Edelsbrunner, D.~Letscher and A.~Zomorodian, Topological persistence and simplification,
Discrete Comput.\ Geom.\ 28 (2002), 511--533.

\bibitem{weil} A.~Weil, Sur certains groupes d'op\'erateurs unitaires, Acta Math.\ 111 (1964), 143--211.

\bibitem{kudla} S.~S.~Kudla, Seesaw dual reductive pairs, in: Automorphic Forms of Several Variables (Katata, 1983),
Progress in Mathematics 46, Birkh\"auser, 1984, 244--268.

\bibitem{siegel} C.~L.~Siegel, \"Uber die analytische Theorie der quadratischen Formen, Ann.\ of Math.\ (2) 36 (1935),
527--606.

\bibitem{howe} R.~Howe, $\theta$-series and invariant theory, in: Automorphic Forms, Representations and
$L$-functions (Corvallis, 1977), Proc.\ Sympos.\ Pure Math.\ 33, Part~1, Amer.\ Math.\ Soc., 1979, 275--285.

\bibitem{ggp} W.~T.~Gan, B.~H.~Gross and D.~Prasad, Symplectic local root numbers, central critical $L$-values, and
restriction problems in the representation theory of classical groups, Ast\'erisque 346 (2012), 1--109.

\bibitem{fontaine} J.-M.~Fontaine, Le corps des p\'eriodes $p$-adiques, with an appendix by P.~Colmez, in:
P\'eriodes $p$-adiques (S\'eminaire de Bures, 1988), Ast\'erisque 223 (1994), 59--111.

\bibitem{alama} J.~Alama, L.~Mamane and J.~Urban, Dependencies in formal mathematics: applications and extraction for
Coq and Mizar, in: Intelligent Computer Mathematics (CICM 2012), Lecture Notes in Computer Science 7362, Springer,
2012, 1--16.

\bibitem{kaliszyk} C.~Kaliszyk and J.~Urban, Learning-assisted theorem proving with millions of lemmas, J.\ Symbolic
Comput.\ 69 (2015), 109--128.

\bibitem{premises} J.~Alama, T.~Heskes, D.~K\"uhlwein, E.~Tsivtsivadze and J.~Urban, Premise selection for mathematics
by corpus analysis and kernel methods, J.\ Automat.\ Reason.\ 52 (2014), 191--213.

\bibitem{mizar40} C.~Kaliszyk and J.~Urban, MizAR 40 for Mizar 40, J.\ Automat.\ Reason.\ 55 (2015), 245--256.

\bibitem{urbantopology} {\raggedright J.~Urban, 130k lines of formal topology in two weeks: simple and cheap
autoformalization for everyone?, arXiv:2601.03298, 6 January 2026. Read here: the file \texttt{mglib/topology.mg} of
\url{https://github.com/mgwiki/mgw_test} as of its commit \texttt{561a2f57e11b} (27 March 2026), accessed 9 December
2026.\par}

\bibitem{bryant} {\raggedright D.~Bryant, J.~J.~Huerta y Munive, C.~Kaliszyk and J.~Urban, Munkres' general topology
autoformalized in Isabelle/HOL, arXiv:2604.07455, 8 April 2026. Read here: the four theories of
\url{https://github.com/JUrban/isa_top_autoform1} as of commit \texttt{90d108779e83} (3 April 2026), accessed
9 December 2026.\par}

\bibitem{afp} J.~C.~Blanchette, M.~Haslbeck, D.~Matichuk and T.~Nipkow, Mining the Archive of Formal Proofs, in:
Intelligent Computer Mathematics (CICM 2015), Lecture Notes in Computer Science 9150, Springer, 2015, 3--17.

\bibitem{lean4lean} M.~Carneiro, Lean4Lean: Verifying a typechecker for Lean, in Lean, arXiv:2403.14064, 2024
(version~3, 2025).

\end{thebibliography}
\end{document}